\documentclass[10pt,leqno]{amsart}

\usepackage[letterpaper,margin=1.08in,footskip=0.36in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{amscd,mathrsfs}
\usepackage{aliascnt}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,pagebackref]{hyperref}
\usepackage[nameinlink,noabbrev]{cleveref}
\usepackage{bookmark}

\hypersetup{
citecolor=OliveGreen,
linkcolor=Mahogany,
urlcolor=MidnightBlue,
pdftitle={The threefold minimal model program in positive characteristic},
pdfauthor={Rahul Ajit},
pdfkeywords={minimal models, threefold flips, positive characteristic, termination}
}

\allowdisplaybreaks
\numberwithin{equation}{section}
\newtheorem{mainthm}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newaliascnt{conjecture}{theorem}

\aliascntresetthe{conjecture}
\newaliascnt{proposition}{theorem}
\newtheorem{proposition}[proposition]{Proposition}
\aliascntresetthe{proposition}
\newaliascnt{lemma}{theorem}
\newtheorem{lemma}[lemma]{Lemma}
\aliascntresetthe{lemma}
\theoremstyle{remark}
\newaliascnt{remark}{theorem}

\aliascntresetthe{remark}

\crefname{mainthm}{Theorem}{Theorems}
\Crefname{mainthm}{Theorem}{Theorems}
\crefname{theorem}{Theorem}{Theorems}
\crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}
\Crefname{theorem}{Theorem}{Theorems}
\crefname{proposition}{Proposition}{Propositions}
\Crefname{proposition}{Proposition}{Propositions}
\crefname{lemma}{Lemma}{Lemmas}
\Crefname{lemma}{Lemma}{Lemmas}
\crefname{remark}{Remark}{Remarks}
\Crefname{remark}{Remark}{Remarks}

\renewcommand{\P}{\mathbf P}
\newcommand{\Q}{\mathbf Q}
\newcommand{\Z}{\mathbf Z}

\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Spec}{Spec}

\theoremstyle{plain}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\R}{\mathbf R}
\newcommand{\OO}{\mathcal O}
\newcommand{\NE}{\overline{\operatorname{NE}}}
\newcommand{\red}{\mathrm{red}}
\DeclareMathOperator{\Proj}{Proj}
\DeclareMathOperator{\Supp}{Supp}
\DeclareMathOperator{\Exc}{Exc}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Diff}{Diff}
\DeclareMathOperator{\mult}{mult}
\DeclareMathOperator{\divi}{div}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,itemsep=2pt}
\setlist[itemize]{leftmargin=*,itemsep=2pt}
\title[Threefold MMP]{MMP for threefolds in positive characteristic}
\author{Contributors: Rahul Ajit} \author{Christopher Hacon}
\address{Department of Mathematics, The University of Kansas, 405 Snow Hall, Lawrence KS 66045-2142}
\email{rahulajit@ku.edu}
\address{Department of Mathematics, The University of Utah, JWB 233, Salt Lake City, UT 84112}
\email{hacon@math.utah.edu}

\date{15 December 2026}
\begin{document}

\begin{abstract}
This draft establish the relative minimal model program with ample scaling
for $\mathbb Q$-factorial dlt threefold pairs $(X,B)$ with real
boundary over perfect fields of characteristic $p>0$. If $K_X+B$
is pseudo-effective over the base, termination holds even
without scaling.

The draft also proves the relative cone theorem for log canonical threefolds
and the relative base point free theorem for klt threefolds.

\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

The main difficulty in running the threefold minimal model program
in small characteristic is the construction of flips. For $p>5$,
Hacon and Xu constructed pl-flips of projective threefolds with
standard coefficients over an algebraically closed field
\cite[Theorem~4.12]{HX}. For the cone theorem, minimal models and
the extension to log canonical pairs in this range see
\cite{CTX,Birkar,BW,WaldronLC,HNT}. Hacon and Witaszek constructed
flips in characteristic five. Over perfect fields of characteristic
$p>3$ they obtained a terminating program with scaling and the
projective cone theorem
\cite[Theorems~1.1, 1.2, 1.4 and Remark~7.3]{HWfive}.

We give a uniform proof in positive characteristic.

\begin{mainthm}\label{main:mmp}
Let $k$ be a perfect field of characteristic $p>0$. Let
$(X,B)$ be a $\Q$-factorial dlt threefold with effective real boundary,
projective over a normal quasi-projective variety $T$ over $k$.
Set $D=K_X+B$.
\begin{enumerate}
\item For every ample real divisor $A$ over $T$ there exist finitely
many integral curves $C_i$ in fibers of $X\to T$ such that
\[
      \NE(X/T)=\NE(X/T)_{D+A\ge0}+\sum_i\R_{\ge0}[C_i].
\]
The normalization of $C_i$ has genus zero over its field of constants
$k_i=H^0(C_i^\nu,\OO_{C_i^\nu})$, and $0<-D\cdot_k C_i\le 4[k_i:k]$.
\item Every $D$-negative extremal ray over $T$ has a contraction.
If the contraction is small, its flip exists. A divisorial
contraction or a flip again gives a $\Q$-factorial dlt pair.
\item Let $H$ be a real divisor ample over $T$ with $D+H$ nef over $T$. A $D$-MMP
with scaling of $H$ exists and every such program terminates. It
ends with a log minimal model if $D$ is pseudo-effective over $T$
and with a Mori fiber space otherwise.
\item If $D$ is pseudo-effective over $T$, every $D$-MMP over $T$
terminates.
\end{enumerate}
\end{mainthm}

The bound in (i) is sharp, as is seen by taking a line in $\P^3$.
The factor $[k_i:k]$ is necessary even on a smooth threefold.
For instance, on the blow-up of a closed point of degree $d$ in
$\P^3_k$ every contracted integral curve has anticanonical degree
divisible by $2d$. For the degree factor over a general field
see \cite[Theorem~1.1 and Lemmas~3.6, 4.1]{DasWaldron}. In every positive
characteristic Das and Waldron proved a cone theorem for
$\kappa(D)\geq0$ with the bound $4d_C$ for all but finitely many
generators, in their notation. They also constructed contractions in algebraic spaces
for projective $\Q$-factorial dlt threefolds with $D$ pseudo-effective
\cite[Theorems~4.9 and~4.14]{DasWaldron}.

In fact (i) holds for any log canonical threefold pair projective
over $T$. We also prove the relative base point free theorem.
Let $(X,\Delta)$ be a klt threefold pair projective over $T$ and
$L$ a nef $\Q$-Cartier divisor over $T$. If $L-(K_X+\Delta)$ is nef
and big over $T$, then $L$ is semiample over $T$. Both assertions
hold without assuming $\Q$-factoriality (Proposition~\ref{g:ground}).

For $p>5$, see \cite[Theorem~1.1]{XuBPF} when $L$ is big and
\cite[Theorem~2.9]{GNT} for the relative theorem. Hacon and
Witaszek proved relative base point freeness for $p>3$ without
assuming that $X$ is $\Q$-factorial or $L$ is big
\cite[Theorem~1.3]{HWfive}.

In arbitrary positive characteristic, Hacon and Witaszek ran the
relative program over a $\Q$-factorial birational base when the
exceptional locus is contained in the round down
\cite[Theorem~1.1]{HWrel}. For the program starting on a log
resolution whose exceptional locus supports a relatively ample
divisor see \cite[Theorem~9]{KollarRel}. We use the relative base
point free theorem of Bhatt et al.\ for $\Q$-factorial klt
threefolds and big $L$ \cite[Theorem~9.17]{BMPSTWW}.

\subsection{Construction of flips}
For a $\Q$-factorial dlt threefold over a perfect field of
positive characteristic, Hacon and Witaszek construct the flip
when two components of the round down have opposite signs on
the flipping ray \cite[Proposition~3.4]{HWrel}, cf.\
\cite[Remark~4.4]{HW}. We consider the case of a single
component.

\begin{mainthm}\label{main:pl}
Let $k$ be an algebraically closed field of characteristic $p>0$.
Let $f\colon X\to Z$ be a small projective birational contraction
of normal threefolds with $X$ $\Q$-factorial and $\rho(X/Z)=1$.
Suppose that $(X,S+B)$ is plt, $S$ is prime, $B\geq0$ is a real divisor
and $\lfloor S+B\rfloor=S$. If $-S$ and $-(K_X+S+B)$ are ample
over $Z$, then
\[
                  \mathcal R=\bigoplus_{m\ge0}\OO_Z(mf_*S)
\]
is a finitely generated $\OO_Z$-algebra. The morphism
$f^+\colon X^+=\Proj_Z\mathcal R\to Z$ is the flip.
The pair $(X^+,S^++B^+)$ is $\Q$-factorial plt and $\rho(X^+/Z)=1$.
\end{mainthm}

Work locally at a flipping point. Since the algebra depends only on
$S$, we may take $B$ rational. For a sufficiently divisible multiple
$Q$ of $K_X+S+B$, denote by $C_i$ the image of restriction in
degree $iQ$ to the normalization of $S$. Following
Shokurov \cite{ShokurovPrelimiting}, we study the moving parts
on a resolution of the surface, cf.\ \cite[\S 2.4]{Corti} and
\cite[\S\S 4.2--4.4]{HX}. The systems we use are
\[
       \widehat C_i=\{s\mid s^{p^e}\in C_{ip^e}
                                  \text{ for some }e\ge0\}.
\]
Suppose that $s$ extends
on a finite cover of degree $qd$, where $q$ is a power of $p$ and
$p\nmid d$. If the extension agrees with $s$ on the full inverse
image of $S$ at its generic point, its characteristic
polynomial there is $(X^q-s^q)^d$. The coefficient of $X^{qd-q}$
gives an extension of $-ds^q$.

Thus it suffices to lift $s$ on a finite cover, which may depend
on $s$. To find such a cover,
write $U$ for the punctured spectrum of the local ring at the
flipping point, $T=S\cap U$ and $M=K_U+T-iQ|_U$. The obstruction
is a class in $H^1(U,\OO_U(K_U-M))$, dual to $H^1(U,\OO_U(M))$.
If it survives every finite cover, it pairs nontrivially with a class
which is the linear term of a multiplicative cocycle
\[
        1+a_1t+\cdots+a_Nt^N\bmod t^{N+1},
                 \qquad a_j\in\OO_U(jM),
\]
for any prescribed $N$ (Proposition~\ref{a:cover}).

The advantage of these cocycles appears on restricting to $T$.
After applying Frobenius sufficiently many times, the relevant
class extends across the exceptional curves on a resolution of
the surface. To remove Frobenius we take logarithmic differentials
of the local changes of trivialization. If the pole bound in degree $r$ is
exceeded by $\lambda>0$, the excess in degree $pr$ is at least
$p\lambda$, provided $pr\le N$. In the remaining
degrees the restriction to the offending curve has a twist of
sufficiently negative degree to rule out the pole. This is the
content of Proposition~\ref{a:surface}. For related uses of Witt
vectors and logarithmic differentials see \cite{KTT,TWY}.

We obtain saturation for the systems $\widehat C_i$
(Proposition~\ref{b:saturation}). It first implies that all their
moving parts $M_i$ are defined on one surface. It then suffices to
round two divisors at once. For $i$ large, choose $0<j<i$ so that
$(j/i)M_i$ is close to an integral divisor $L$. The same error
with opposite sign occurs in approximating $((i-j)/i)M_i$ by
$M_i-L$. Saturation and multiplication give
\[
           M_i=L+(M_i-L)\le M_j+M_{i-j}\le M_i .
\]
Thus the moving parts are generated under addition in bounded
degree. A pencil and the lifting of powers of its two generators
finish the proof.

\subsection{The global argument}
We first run the program along the round down and deduce the
existence of flips. The big case of base point freeness gives the
birational contractions needed in the proof of the cone theorem.
Over an algebraically closed field, adjunction bounds the length
of birational rays by three. In
the fiber type case the sharp bound of four follows from the
bend-and-break theorem of Jovinelly, Lehmann and Riedl
\cite[Theorem~1.1]{JLR}.

For base point freeness the main remaining case is that of a nef
adjoint $D$ of nef dimension two with big boundary. We subtract
from $D$ a small multiple of a divisor coming from the nef
reduction. For a counterexample of least Picard number the
length bound allows us to make the difference nef by finitely
many $D$-trivial flips. On a surface section we can
then apply Keel's criterion \cite[Theorem~1.9]{Keel}.

For projective lc threefolds with rational boundary over a perfect
field of characteristic $p>3$, Xu deduced termination in the
pseudo-effective case from
nonvanishing \cite[Theorems~1.4 and~1.5]{Xu}. For $p\ge5$ Stigant proved
termination of every relative dlt threefold program when the image
in the base has positive dimension \cite[Theorem~1.1]{Stigant}.
Over an algebraically closed
field of characteristic $p>5$, Yang, Ye and Zhang proved
termination in the pseudo-effective case for generalized lc
threefolds with nef part as in Section~\ref{e:generalized} \cite[Theorem~1.1]{YYZ}, as well as the
ascending chain condition for their thresholds
\cite[Theorem~1.4]{YYZ}. In this range the preprint \cite[Corollary~1.2]{TerminationAixiv}
proposes a proof of termination for arbitrary sequences of flips of projective $\Q$-factorial
dlt threefolds over an algebraically closed field, even when the
adjoint is not pseudo-effective.

Suppose now that $D$ is pseudo-effective over a projective base
and that we are given a sequence of flips. We run a second program
with scaling. Even if this program were infinite, its nef
divisors would give a weak Zariski decomposition. Following
\cite{YYZ}, we use the nef part of this decomposition to define
generalized log canonical thresholds along the given sequence.
The coefficients and nef weights used to test the thresholds
stay in fixed finite sets. Special termination allows us to
discard an initial segment and strictly increase the threshold.
Iteration contradicts the ascending chain condition proved in
Theorem~\ref{e:threshold}. Finally we pass to quasi-projective bases
and lift each prescribed birational step over a perfect field to
a finite sequence of steps over its algebraic closure.

In particular the construction in Sections~\ref{a:local}
and~\ref{b:section} works also in characteristics two and three.
It uses neither strong $F$-regularity of the adjoint surface
nor a bound on the Cartier index of the log canonical divisor.

\section{Preliminaries}\label{pre}

Until Section~\ref{g:section} the ground field is algebraically closed
of characteristic $p>0$, unless otherwise specified. All varieties
are quasi-projective. A contraction is a projective morphism
$f\colon X\to Y$ of normal varieties with $f_*\OO_X=\OO_Y$.

We use the terminology of \cite[\S 2]{KM} and \cite[\S\S 2,4]{Kol}.
Boundaries are effective and may have real coefficients. We call
an lc pair dlt if it has simple normal crossings at the generic
point of every lc center \cite[Definition~2.8]{Kol}. We identify a
prime divisor over $X$ with the corresponding normalized valuation.
Its log discrepancy $A(E,X,B)$ is one minus its coefficient in the
crepant boundary on a model on which it appears. For a rational Weil
divisor $D$ we write $\OO_X(D)=\OO_X(\lfloor D\rfloor)$.

We use projective log resolutions in dimension at most three
\cite[Propositions~4.1--4.2]{CP1}, \cite[Theorem, p.~1839]{CP2},
\cite[Corollary~0.4 of the arXiv version]{CJS}.
For the projective form used here see
\cite[Theorem~1.1 and Propositions~4.3--4.4]{CPArith} and
\cite[Theorem~2.13 and Proposition~2.14]{BMPSTWW}.
To include prescribed divisorial valuations, take the normalized graph
of models carrying them before resolving.

In a $D$-MMP we contract one $D$-negative extremal ray at a time
and follow each small contraction by its flip. All models are projective
over the given base. In a flip both contractions have relative Picard
number one. In a program with
scaling of $H$ we require the ray to be trivial for $D+\lambda H$,
where $\lambda$ is the least nonnegative number making this divisor
nef over the base. Here and below divisors on successive models denote
the corresponding transforms. On birational models we take
canonical divisors defined by the same rational top form. A program ends when $D$ becomes nef
or a contraction of fiber type is reached. For log minimal models
and Mori fiber spaces we use \cite[Definitions~2.1--2.2]{HNT},
with the above convention on dlt pairs.

\subsection{Divisors and curves}
Write $\NE(X/T)$ for the closed cone of curves and $\equiv_T$ for
numerical equivalence over $T$. A real Cartier divisor is pseudo-effective
over $T$ if its class is in the closure of the cone of effective
real Cartier divisors in $N^1(X/T)$. For finite dimensionality
take a resolution $W$ of a projective closure of $X$, and let $U$
be the inverse image of $X$. Then
\[
             N^1(X/T)\hookrightarrow N^1(U/T)\longleftarrow N^1(W).
\]
The first map is injective by lifting curves and the second is
surjective by taking closures of divisors. We use the relative
Kleiman criterion \cite[Theorem~1.44]{KM}.

A divisor $L$ is big over $T$ if its class lies in the interior
of the pseudo-effective cone. Equivalently, $L=A+E$ with $A$ ample
over $T$ and $E\geq 0$. Indeed, subtract a small ample class and
approximate the difference by effective classes. Conversely, ample
classes belong to the cone, since a relatively ample Cartier divisor
becomes very ample after taking a multiple and twisting from $T$.

Fix a relatively ample Cartier divisor $H$. The integral curves in
fibers of $X\to T$ of bounded $H$-degree represent only finitely
many numerical classes over $T$. Indeed, choose Cartier divisors $L_j$ whose
classes form a basis of $N^1(X/T)$. The ampleness of $mH\pm L_j$
for $m\gg 0$ bounds all the integers $L_j\cdot C$. The same argument
shows that the slice $H=1$ of the cone is compact.

\begin{lemma}\label{pre:face}
Let $X\xrightarrow{f}Y\to T$ be projective morphisms and let $H$ be
ample on $Y$ over $T$. Then
\[
 \NE(X/Y)=\NE(X/T)\cap (f^*H)^\perp .
\]
\end{lemma}
\begin{proof}
If a class on the right does not belong to the left hand side, separation
and a small ample perturbation give an $f$-ample divisor $L$ negative
on that class. But $L+mf^*H$ is ample over $T$ for $m\gg0$.
\end{proof}

Recall that for a projective birational morphism $f$, an
$f$-anti-nef real Cartier divisor $E$ is effective whenever $f_*E$
is effective \cite[Lemma~3.39]{KM}, \cite[\S 2.3]{Birkar}. We will
use this negativity lemma repeatedly.

\begin{lemma}\label{pre:comparison}
Let $X\dashrightarrow X'$ be a divisorial contraction or a flip
over $Z$. Denote by $p,q$ the projections from a common resolution.
Let $L,L'$ be corresponding real Cartier divisors, with $L'$ the
pushforward of $L$.
\begin{enumerate}
\item If $L$ is numerically trivial over $Z$, then $p^*L=q^*L'$.
\item If $-L$ and $L'$ are ample over $Z$, then $p^*L-q^*L'$ is
effective and $q$-exceptional. Its support is the inverse image of
the exceptional locus on $X$, and, for a flip, also of the exceptional
locus on $X'$.
\end{enumerate}
\end{lemma}
\begin{proof}
The difference is $q$-exceptional. In the first case apply negativity
with both signs. In the second, work first on the normalized graph.
The difference is anti-nef over $q$, hence effective. Its degree is
strictly negative on every curve in a fiber of the graph over $Z$,
since at least one projection is nonconstant on that curve. Hence
every such curve is contained in its support. The graph is an
isomorphism over the common isomorphism locus, and its fibers over
$Z$ are connected. This gives the assertion on the graph, since
over any open where one small contraction is an isomorphism so is
the other. Indeed smallness makes the divisor on the other model
a pullback there, precluding any contracted curve by relative ampleness.
Pullback preserves support for
effective real Cartier divisors. Indeed in the span of a finite number
of principal divisors the effective cone is cut out by rational linear
inequalities, so locally such a divisor is a positive combination of
effective rational Cartier divisors.
\end{proof}

In particular, a numerical proportionality over the contraction of
one ray persists on the flip. We also use the following elementary
factorization. A morphism to a variety which is
constant on the closed fibers of a contraction $f:X\to Y$ factors
through $f$. Indeed the reduced image of the graph over $Y$ is
proper and quasi-finite, hence finite over $Y$. Its algebra is
contained in $f_*\OO_X=\OO_Y$, so this image is isomorphic to $Y$.

\begin{lemma}\label{pre:perturb}
Let $(X,B)$ be an lc or klt pair of dimension at most three,
projective over $T$, and let $A$ be semiample over $T$. For
$\mathbb K=\Q$ or $\R$, if $B,A$ have coefficients in $\mathbb K$
and $A$ is $\mathbb K$-Cartier, one can choose $A'\geq0$ with
$A'\sim_{\mathbb K,T}A$ so that $(X,B+A')$ has the same property.
One may likewise preserve dlt and the reduced boundary in the dlt case.
\end{lemma}
\begin{proof}
A semiample real divisor is a positive linear combination of semiample
Cartier divisors. For a rational divisor take rational weights, by
rational linear algebra. Replacing each summand by a relatively generated
multiple and dividing its coefficient accordingly, twist from the base
to obtain globally generated divisors. Compactify the graph of the product of their maps and take
a projective log resolution $W$ of the compactification with the closure
of the boundary and the complement of $X$. Over $X$ write
$K_W+B_W=f^*(K_X+B)$. The closure of the positive part of $B_W$ is
a simple normal crossings boundary. Apply \cite[Theorem~1]{TP} on $W$
to this boundary and the weighted sum of the pullbacks from the projective spaces.
Over $X$ the resulting effective divisor is the pullback of its pushforward,
since it differs from a pullback by a sum of principal divisors.
Restoring the negative part of $B_W$ can only improve discrepancies.

For a dlt pair apply the lc assertion to $2A$ and halve the result.
Every place with positive log discrepancy still has positive log
discrepancy and no new component has coefficient one. The old lc
centers are generically disjoint from the added divisor, which proves
the assertion.
\end{proof}

\subsection{Adjunction and the reduced boundary}

\begin{lemma}\label{ch:count}
Let $(X,B)$ be klt of dimension at most three. There are only finitely
many exceptional divisors over $X$ of log discrepancy at most one.
\end{lemma}

\begin{proof}
We recall the argument of \cite[Proposition~2.36]{KM}.
At the generic point of the center of $v$ on a log resolution, take
regular parameters $x_1,\ldots,x_c$ adapted to the crepant boundary,
with coefficients $b_j$, putting $b_j=0$ for the extra parameters.
Then
\[
                    A(v,X,B)\ge\sum_j(1-b_j)v(x_j).
\]
Indeed, complete the parameters by lifts of a separating
transcendence basis of the residue field. In the pullback of the
resulting volume form at most one differential contributes a
differential of a uniformizer at $v$.

For a place exceptional over the resolution with $A\le1$, every
parameter must therefore occur in the boundary. Moreover the sum
of their orders is bounded by the reciprocal of the smallest
$1-b_j$ on the resolution. Replacing the boundary by its reduced
support gives a nonnegative integral log discrepancy strictly
less than one, hence zero. Blow up the intersection of two
components through the center. The reduced total transform is
crepant for the reduced pair, so the new center is again a stratum,
by the displayed inequality. The sum of the orders drops by the
smaller of the two orders. There are only finitely many choices at
each stage, and the bound on the number of blow-ups proves the lemma.
\end{proof}

Let $(X,S+B)$ be a $\Q$-factorial dlt pair of dimension at most three
and let $S$ be a component of the round down. We take adjunction on the normalization and write
\[
                  (K_X+S+B)|_{S^\nu}=K_{S^\nu}+\Diff_{S^\nu} B .
\]
Here the different is $\Diff_{S^\nu}0+B|_{S^\nu}$, where the
restriction is defined componentwise by Cartier multiples
\cite[Theorem~2.31 and Proposition~2.35]{Kol}, cf.\
\cite[Proposition~4.5 and Lemma~4.8]{Kol}. We use only the
residue calculation in codimension one, where lowering the other
coefficients gives a plt surface pair. The formula extends by
linearity to real coefficients. On a log resolution, adjunction to the
strict transform gives the crepant boundary by restriction of the
remaining terms. Thus each lc center of the induced pair maps to
an ambient lc center, at whose generic point the pair has simple
normal crossings. In particular the induced pair is dlt, and klt
if $(X,S+B)$ is plt. Since $(X,S)$ is plt, $S$ is regular in codimension
one by \cite[Theorem~2.31]{Kol}.

\begin{lemma}\label{ch:hull}
Let $S$ be a component of the round down of a $\Q$-factorial dlt
threefold pair and let $\gamma\colon S^\nu\to S$ be its normalization.
Then $\gamma$ is a universal homeomorphism. There is a power $q$ of $p$
such that for every invertible sheaf $\mathcal L$ on $S$ and every
section $s$ of $\gamma^*\mathcal L$, $s^q$ descends to $S$.
\end{lemma}

\begin{proof}
Apply \cite[Theorem~1.2]{HWrel} to the plt pair $(X,S)$.
The second is local at the finitely many nonnormal points of $S$.
At such a point let $A\subset B$ be the local rings of $S$ and
$S^\nu$. They have the same residue field $k$, and $B/A$ has
finite length. Hence the conductor contains $\mathfrak m_B^q$ for
$q\gg0$. Writing $b=c+u$ with $c\in k$ and $u\in\mathfrak m_B$,
we get $b^q=c^q+u^q\in A$. Take a common exponent and use local
trivializations of $\mathcal L$.
\end{proof}

\begin{theorem}[Special termination]\label{ch:special}
In a sequence of flips of a fixed $\Q$-factorial dlt threefold pair
over $T$, with all models $\Q$-factorial, the
flipping and flipped loci are eventually disjoint from the respective
round downs.
\end{theorem}

\begin{proof}
This is Theorem~\ref{e:special} with zero nef part. Its proof uses
only the preliminaries of this section and adjunction on surfaces.
In particular it concerns a given sequence of flips and does not
require existence of flips. For the ordinary case see also
\cite[Theorem~9.7]{BMPSTWW}, cf.\ \cite[Theorem~4.2.1]{Fujino},
\cite[Proposition~5.5]{Birkar}, \cite[Theorem~2.6]{GNT} and
\cite[Theorem~2.12]{HW}.
\end{proof}

\section{Lifting sections on a punctured threefold}\label{a:local}

A section on a divisor gives rise to an obstruction in the first
cohomology group of a divisorial sheaf. To show that this obstruction
vanishes on a finite cover we shall test it against the first
coefficients of certain power series. The number of coefficients
needed will be determined on a surface.

We work in the Zariski topology. For a rational divisor $D$ on a
normal integral scheme put
\[
 \mathcal I_n(D)=\bigoplus_{i=1}^n\OO(\lfloor iD\rfloor)t^i,
 \qquad \mathcal G_n(D)=1+\mathcal I_n(D)
\]
with multiplication modulo $t^{n+1}$. The successive kernels of
truncation of $\mathcal G_n(D)$ are the additive sheaves
$\OO(\lfloor iD\rfloor)$. Thus $\mathcal G_n(D)$ is acyclic on
affines. Write $r_1$ for the first coefficient. We use the maps
\[
 F\colon\mathcal G_n(D)\longrightarrow\mathcal G_n(pD),\qquad
 [a]\colon\mathcal G_n(D)\xrightarrow{\sim}\mathcal G_n(D-\divi(a)),
\]
where $F$ raises the coefficients to their $p$-th powers and, for
a nonzero rational function $a$, $[a]$ substitutes $at$ for $t$.

\subsection{The obstruction on the threefold}

Let $(R,\mathfrak m)$ be the local ring of a normal threefold at a
closed point, $U=\Spec R\setminus\{\mathfrak m\}$ and $K=K_U$.
By a cover $\pi\colon V\to U$ we mean the part over $U$ of the
normalization of $R$ in a finite extension of its fraction field,
taken in a fixed algebraic closure. It is finite by excellence.
We pull back divisors with their ramification indices. Indeed,
going down and incomparability give equality of heights. Pullback
respects principal divisors and the order inequalities defining
divisorial sheaves.
On covers $K$ denotes the pullback of $K_U$.

\begin{proposition}\label{a:cover}
Let $M$ be an integral Weil divisor on $U$ such that
\begin{equation}\label{a:ray}
               K-M\sim_{\Q}-\rho M,\qquad \rho\in\Q_{\ge0}.
\end{equation}
Suppose that $\delta\in H^1(U,\OO_U(K-M))$ satisfies, for some $n\ge1$,
\[
 \delta\smile r_1\eta=0\quad\text{in }H^2(U,\omega_U)
       \qquad\text{for all }\eta\in H^1(U,\mathcal G_n(M)).
\]
Then $\pi^*\delta=0$ in $H^1(V,\OO_V(\pi^*(K-M)))$ for some cover.
\end{proposition}

Set $\mathcal E^\dagger=\mathcal{H}om(\mathcal E,\omega_U)$.
We recall the duality we need, since $R$ need not be
Cohen--Macaulay.

\begin{lemma}\label{a:duality}
There is a $k$-linear functional on $H^2(U,\omega_U)$ such that
for every coherent reflexive sheaf $\mathcal E$ the pairing
\[
 H^1(U,\mathcal E)\times H^1(U,\mathcal E^\dagger)
   \xrightarrow{\ \smile\ } H^2(U,\omega_U)\longrightarrow k
\]
given by evaluation is a functorial perfect pairing of
finite dimensional spaces.
\end{lemma}

\begin{proof}
Extend $\mathcal E$ reflexively to $\Spec R$ by taking the double
dual of a coherent extension. Let $N$ be the completion of this
module over $A=\widehat R$. Flat base change commutes with cohomology
on the puncture and with taking duals. It commutes with formation
of the canonical module by the $\operatorname{Ext}$ description
over a regular local ring.

Choose parameters giving a finite inclusion $P=k[[u,v,w]]\subset A$.
The ring $A$ is normal by excellence. As a $P$-module $N$ satisfies
$S_2$, since the depth at a prime is the minimum of the depths at
the primes above it and the heights agree. By Auslander--Buchsbaum,
$N$ is locally free on the puncture of $\Spec P$ and has a free
resolution $0\to L_1\xrightarrow{i}L_0\to N\to0$ over $P$.
By finite duality \cite[Tags 0AWX, 0AX1 and 0DW3]{Stacks},
\[
 \omega_A=\Hom_P(A,P),\qquad
 \Hom_A(N,\omega_A)=N^*:=\Hom_P(N,P)
\]
where the second identification is by evaluation at $1$.

Put $J=H^3_{(u,v,w)}(P)$ and $C=\operatorname{coker}(i^*)$.
On the puncture of $\Spec P$ the resolution and its dual are exact
and $H^1(\OO)=0$, $H^2(\OO)=J$. Since the map of punctures is finite,
the two groups after base change are respectively
\[
             \ker(i\otimes J)=\Hom_P(C,J),\qquad C .
\]
The module $C$ has finite length. The pairing followed by
evaluation at $1$ is evaluation into $J$ up to sign. Indeed,
lift a cocycle in $N$ to a cochain $a$ in $L_0$ and write
$da=ib$. For $\ell\in L_1^*$ take local lifts $c$ to $L_0^*$.
Then $dc$ represents the class of $\ell$ and
$d(a\smile c)=\ell(b)-a\smile dc$.
Taking the coefficient of $(uvw)^{-1}$ in $J$ identifies
$\Hom_P(C,J)$ with the $k$-dual of $C$. Indeed the inverse sends
a linear form $l$ to the map
\[
 z\longmapsto\sum_{i,j,h\ge0} l(u^iv^jw^hz)u^{-i-1}v^{-j-1}w^{-h-1}.
\]
Faithful flatness gives finite length before completion, so the
original groups agree with the completed ones. The composite of base
change, evaluation at $1$ and the above coefficient map is independent
of $\mathcal E$.
\end{proof}

\subsection{Lifting a cocycle}

Put $\mathcal L_i=\OO_U(iM)$. Fix a finite affine covering $(U_a)$.
We consider sheaves $\mathcal E$ obtained by gluing
$\bigoplus_{i=1}^m\mathcal L_i$ by lower triangular matrices with
ones on the diagonal. The entry in position $(i,j)$ belongs to
$\mathcal L_{i-j}=\mathcal{H}om(\mathcal L_j,\mathcal L_i)$ by the
order inequalities at prime divisors. On each cover we use the
same matrices with $K,M$ replaced by their pullbacks, always
taking $\dagger$ with respect to $\OO_V(\pi^*K)$. This gives
compatible maps of \v Cech complexes for the sheaves and their
duals by inclusion of rational functions. Deleting the last
summand gives a locally split surjection $\mathcal E\to\mathcal E'$
on each cover.

Let $D(\mathcal E)\subset H^1(U,\mathcal E^\dagger)$ consist of
the classes which vanish on some cover. This is a subspace by
taking composita. Denote its annihilator in $H^1(U,\mathcal E)$
under Lemma~\ref{a:duality} by $A(\mathcal E)$.

\begin{lemma}\label{a:extend}
Under \eqref{a:ray}, if $m>1$, the projection induces a surjection
$A(\mathcal E)\to A(\mathcal E')$.
\end{lemma}

\begin{proof}
By Lemma~\ref{a:duality} it suffices to prove injectivity of
\[
 H^1(U,\mathcal E'{}^\dagger)/D(\mathcal E')
             \longrightarrow H^1(U,\mathcal E^\dagger)/D(\mathcal E).
\]
On a cover where the image vanishes, the original class is the
coboundary of a section $s$ of $\OO_V(K-mM)$, by dualizing the
locally split sequence with kernel $\mathcal L_m$. We extend $s$
as a functional on $\mathcal E$ on a further cover. We suppress
pullback signs.

We may suppose $s\ne0$. Write $H=\divi(s)+K-mM\ge0$ and
$b=m-1+\rho>0$. Since $H\sim_\Q-bM$, taking a root of a rational
function on a further cover gives $w$ with
\[
     \divi(w)-M=H/b,\qquad
     \divi(s/w^{m-1})+K-M=(\rho/b)H .
\]
Multiplication on summand $i$ by $w^{i-1}$ gives a map
$\mathcal E\to\mathcal L_1\otimes\mathcal V$, where $\mathcal V$
is a vector bundle. In fact conjugating the matrices multiplies
entry $(i,j)$ by $w^{i-j}$, making it regular.

The filtration of $\mathcal V$ by the last summands splits on a
further cover. Indeed it suffices by induction to kill finitely many
classes in $H^1(V,\OO_V)$ for any given cover. This space is finite
dimensional by Lemma~\ref{a:duality} since $\pi_*\OO_V$ is reflexive
by the height one intersection criterion. We recall the argument of \cite[Lemma~2.2]{HL}.
For an additive cocycle
$a_{ij}$ on a finite affine covering, linear dependence of the
Frobenius iterates gives a monic additive polynomial $P_0$ over $k$
with $P_0(a_{ij})=c_j-c_i$. Adjoin a root $z_0$ of $P_0(z_0)=c_0$.
Then $z_i=z_0+a_{0i}$ is regular above chart $i$ by normality
since $P_0(z_i)=c_i$, and $z_j-z_i=a_{ij}$. After splitting,
retract onto the last summand and multiply by $s/w^{m-1}$. The
resulting functional extends $s$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{a:cover}]
Suppose $\delta\notin D(\mathcal L_1)$. There is then a class
in $A(\mathcal L_1)$ pairing nontrivially with $\delta$. We
shall lift this class to $H^1(U,\mathcal G_n(M))$.

Put $I_m=\mathcal I_m(M)$. We construct a multiplicative cocycle
$g_{ab}=1+x_{ab}$ in $1+I_m$. It glues copies of $I_m$ by
multiplication from chart $b$ to chart $a$, giving a sheaf
$\mathcal E_m$ as above. The identity
\[
                x_{ac}=x_{ab}+g_{ab}x_{bc}
\]
says precisely that $x$ is an additive cocycle in $\mathcal E_m$,
written in the first chart on each overlap. We require its class
to belong to $A(\mathcal E_m)$. For $m=1$ take a representative
of the chosen class times $t$.

Now $1+I_m$ acts on $I_{m+1}$ since terms of degree $m+1$
annihilate $I_{m+1}$. Hence $g_{ab}$ already defines the next
sheaf $\mathcal E_{m+1}$, projecting onto $\mathcal E_m$.
By Lemma~\ref{a:extend} lift the class of $x$ to
$A(\mathcal E_{m+1})$. Choose a representative $y_{ab}$
projecting to $x_{ab}$ itself, by lifting the correcting zero
cochain on each chart. Then
\[
          y_{ac}=y_{ab}+g_{ab}y_{bc}
                =y_{ab}+(1+y_{ab})y_{bc}.
\]
Thus $1+y_{ab}$ is the desired cocycle. Its action on $I_{m+1}$
is the one used to lift the class.
At $m=n$ we obtain a contradiction to the hypothesis on $\delta$.
\end{proof}

\begin{corollary}\label{a:power}
Let $T$ be a prime divisor on $U$ and $D$ Cartier. Suppose that
the coboundary of $s\in H^0(T,\OO_T(D))$ for
\[
 0\to\OO_U(D-T)\to\OO_U(D)\to\OO_T(D)\to0
\]
vanishes in $H^1(V,\OO_V(\pi^*(D-T)))$ on a cover
$\pi\colon V\to U$ of degree $qd$, where $q$ is a power of $p$
and $p\nmid d$. Then $s^q$ lifts to $H^0(U,\OO_U(qD))$.
\end{corollary}

\begin{proof}
Correct the pullbacks of local lifts by a zero cochain in
$\OO_V(\pi^*(D-T))$ to obtain a section $v$ of $\OO_V(\pi^*D)$.
In a local frame take the characteristic polynomial
$X^{qd}+a_1X^{qd-1}+\cdots+a_{qd}$ of multiplication by $v$
in the field extension. The $a_i$ are sections of $\OO_U(iD)$,
by change of frame and normality. Indeed at each prime divisor
multiplication preserves the finite free integral closure of
the discrete valuation ring.

At the generic point of $T$ let $B$ be this integral closure,
$t$ a uniformizer downstairs and $\tilde s$ a local lift of $s$.
At each prime $P$ above $T$ the order of $v-\tilde s$ is at least
$\ord_P t$, the coefficient of $\pi^*T$ at $P$. Thus
$v-\tilde s\in tB$. Multiplication by $v$ on all of $B/tB$ is
scalar, so the polynomial reduces to $(X^q-s^q)^d$. Hence $-a_q/d$
restricts to $s^q$ at the generic point and therefore on $T$.
\end{proof}

\subsection{Frobenius on a punctured surface}

Let $Y$ be the spectrum of the local ring of a normal surface at a
closed point $y$ and $T=Y\setminus\{y\}$. In applying the following
proposition we shall have to subtract the divisor of a section.
Thus $\Lambda$ may have negative coefficients. We adapt the use of
logarithmic differentials in \cite[Theorems~3.27 and~7.13]{TWY}.
For the quasi-$F$-regularity of affine klt surfaces with effective
boundary see \cite[Theorem~7.9]{KTTIII}.

\begin{proposition}\label{a:surface}
Let $\Lambda$ be a rational divisor on $Y$ such that
$P=K_Y+\Lambda$ is $\Q$-Cartier and all log discrepancies
of $(Y,\Lambda)$ are positive. There exists $n\ge1$ such
that for every $e>0$ the kernel of
\[
 F^e\colon H^1(T,\mathcal G_n(P|_T))\longrightarrow
                H^1(T,\mathcal G_n(p^eP|_T))
\]
maps to zero in $H^1(T,\omega_T)$ by $r_1$ followed by the
inclusion $\OO_T(\lfloor P|_T\rfloor)\subseteq\omega_T$.
\end{proposition}

Take a projective resolution $h\colon V\to Y$, isomorphic over
$T$, such that $Z=h^{-1}(y)_{\red}$ is a nonempty divisor and
its union with the strict transforms of the supports of $P$ and
$\Lambda$ has simple normal crossings. Let $E$ be this reduced
union and $\Omega=\Omega^1_{V/k}(\log E)$. Choose an effective
exceptional Cartier divisor $G$ with $-G$ ample over $Y$
\cite[Lemma~10.2]{Kol}. Its support is $Z$ since $G\cdot L<0$
for each component $L$ of $Z$. For sufficiently small rational
$\tau>0$ put
\[
             D=h^*P+\tau G,\qquad \lfloor D\rfloor\le K_V .
\]
Since $D\cdot L<0$, we can choose $n\ge1$ such that for every $L$
\begin{equation}\label{a:degree}
        -nD\cdot L\ge\max\{0,2g(L)-2+(E-L)\cdot L\}.
\end{equation}

\begin{lemma}\label{a:frob}
For an integer $c\ge0$ let $\xi\in H^1(T,\mathcal G_n(p^cD|_T))$.
If $F\xi$ extends to $V$ with coefficients in
$\mathcal G_n(p^{c+1}D)$, then $\xi$ extends with coefficients
in $\mathcal G_n(p^cD)$.
\end{lemma}

\begin{proof}
Put $A=p^{c+1}D$. Cover $V$ by finitely many affine charts $V_a$
with coordinates $x,y$ such that $dx,dy$ form a basis and $E$ is
a union of coordinate axes. Such charts about the closed points
suffice by properness over the local base. We have used that $k$
is perfect. The opens $T_a=V_a\setminus Z$ are affine as well.
Represent $\xi$ by $g_{ab}$ and the extension of $F\xi$ by $P_{ab}$
on these coverings. There are $u_a\in\mathcal G_n(A)(T_a)$ with
\[
                       u_a Fg_{ab}=P_{ab}u_b.
\]
Differentiate the coefficients, keeping $t$ fixed. Then
\[
 \frac{du_a}{u_a}=\sum_{i=1}^n\alpha_{a,i}t^i,\qquad
 \sum_{i=1}^n(\alpha_{a,i}-\alpha_{b,i})t^i=\frac{dP_{ab}}{P_{ab}}.
\]
The coefficient of $t^i$ on the right belongs to
$\Omega(\lfloor iA\rfloor)$ on $V_a\cap V_b$. Indeed the differential
of a monomial in local equations of $E$ is the same monomial times
a logarithmic form. Likewise $\alpha_{a,i}$ satisfies this bound
on $T_a$.

Let $\lambda\ge0$ be least such that
\[
 \alpha_{a,i}\in H^0(V_a,\Omega(\lfloor iA+\lambda G\rfloor))
                         \qquad\text{for all }a,i .
\]
There are only finitely many order conditions along $Z$. Suppose
$\lambda>0$, with equality attained for $a,i$ along a component $L$,
so that the order in a logarithmic basis is $-iA_L-\lambda G_L$.

Since $dx,dy$ form a basis and $k$ is perfect, $x,y$ form a
$p$-basis of $k(V)$ \cite[Tag~07P2]{Stacks}.
The Euler derivations $x\partial_x,y\partial_y$ commute and satisfy
$\partial^p=\partial$, as is seen on the monomials $x^r y^s$,
$0\le r,s<p$, over $k(V)^p$. Both preserve the divisorial bounds
above, since they are regular and tangent to all components of $E$
on the chart. For either derivation, writing $B=\partial u_a/u_a$,
we have
\begin{equation}\label{a:euler}
                       B^p=(1-\partial^{p-1})B .
\end{equation}
Here the power on the left is taken in $k(V)[t]/(t^{n+1})$,
so it multiplies the degree in $t$ by $p$.

To see \eqref{a:euler}, write $\partial^m u_a/u_a$ as the sum over the partitions of
$\{1,\ldots,m\}$ of the products of $\partial^{|I|-1}B$ over
their blocks $I$. This follows by induction, applying $\partial+B$
to pass to the next integer. For $m=p$ cyclic permutation cancels
all terms except those for the partition into singletons and the
one-block partition, giving \eqref{a:euler}.

At the generic point of $L$ these derivations span the logarithmic
tangent sheaf since the other coordinate is a unit there. Choose
one detecting the order of $\alpha_{a,i}$. If $pi\le n$, comparison
of coefficients in \eqref{a:euler} gives
\[
 -piA_L-p\lambda G_L
 =\ord_L(B_i^p)=\ord_L((1-\partial^{p-1})B_{pi})
 \ge -piA_L-\lambda G_L,
\]
where $B_i$ denotes the coefficient of $t^i$. Hence $pi>n$.

Set $H=iA+\lambda G$. The coefficient of $L$ in $H$ is integral,
and $\lfloor iA\rfloor\le\lfloor H\rfloor-L$. Thus the
$\alpha_{b,i}$ agree after restriction to $L$ as sections of
$\Omega(\lfloor H\rfloor)|_L$, giving a nonzero global section.
But $\{H\}$ omits $L$, so
\[
              \lfloor H\rfloor\cdot L\le H\cdot L<nD\cdot L .
\]
By \eqref{a:degree} both ends of the residue sequence
\[
 0\to\omega_L((E-L)|_L)\to\Omega|_L\to\OO_L\to0
\]
have negative degree after twisting by $\lfloor H\rfloor$.
This is a contradiction, so $\lambda=0$.

It remains to change the local frames. On each chart let
$\Pi=(1-(x\partial_x)^{p-1})(1-(y\partial_y)^{p-1})$.
In the above basis $\Pi$ projects onto $k(V)^p$. Write
$\Pi(u_a)=F(v_a)$ coefficientwise. Since $\Pi$ preserves the
bounds on $T_a$, division of orders gives $v_a\in\mathcal G_n(A/p)(T_a)$.
Moreover
\[
                  k_a=\Pi(u_a)/u_a\in\mathcal G_n(A)(V_a).
\]
Indeed for any iterated Euler derivative $D'$ the coefficient
of $t^i$ in $D'(u_a)/u_a$ belongs to $\OO_{V_a}(\lfloor iA\rfloor)$.
This follows by induction, since adding a derivative applies
$\partial+B$ to the quotient and $\lambda=0$. Now
$F(v_ag_{ab}/v_b)=k_aP_{ab}/k_b$ extends to $V_a\cap V_b$.
Divide orders by $p$ to extend $v_ag_{ab}/v_b$ with the asserted
bounds. The cocycle equations hold by density.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{a:surface}]
If $F^e\xi=0$, apply Lemma~\ref{a:frob} successively for
$c=e-1,\ldots,0$. Thus $\xi$ extends to $H^1(V,\mathcal G_n(D))$.
Since $\lfloor D\rfloor\le K_V$, the first coefficient maps to
$H^1(V,\omega_V)$. This group vanishes by
\cite[Theorem~10.4(3a)]{Kol}, applied to $\omega_V$ with zero
nef and exceptional parts. Indeed $Z$ is connected by normality
of $Y$ and $Y$ is affine. Restrict to $T$.
\end{proof}

\section{The restricted algebra and the pl-flip}\label{b:section}

In this section we prove Theorem~\ref{main:pl}. Put $A=K_X+S+B$
and $S_Z=f_*S$. For the time being assume that $B$ is rational.

\subsection{The surface over a flipping point}

Since $f$ is small, it is an isomorphism away from finitely many
closed points of $Z$. Every contracted curve lies in $S$ since it
has negative intersection with an effective Cartier multiple of $S$.
Thus $S$ contains the support of every positive dimensional fiber
by connectedness.

At such a point $z$ pass to $(R,\mathfrak m)=(\OO_{Z,z},\mathfrak m_z)$
and keep the letters
$X,S,S_Z$. Identify the puncture $U$ of $\Spec R$ with its inverse
image. Put $R_S=\OO_{S_Z,z}$, where $S_Z$ has the reduced structure,
and $T=S\cap U$. Let $\gamma\colon P\to S$ and $Y\to\Spec R_S$
be the normalizations. Since $S$ is regular in codimension one,
$T$ is regular and $\gamma$ is a universal homeomorphism by
Lemma~\ref{ch:hull}. The induced birational morphism
$b\colon P\to Y$ is projective and surjective. In particular the
connected fiber over $z$ on $P$ maps onto the finite fiber on $Y$,
so $Y$ is local with puncture $T$.

Choose a rational top form on $X$ of order $-1$ along $S$.
Use its residue for the canonical divisors on all surface models.
Adjunction as in Section~\ref{pre}, cf.\
\cite[(4.2.7)--(4.2.10)]{Kol}, gives
\begin{equation}\label{b:adjunction}
 A|_P=K_P+\Delta_P,\qquad
 \Delta_P=\Diff_P(0)+B|_P,\qquad (P,\Delta_P)\text{ klt}.
\end{equation}
These are equalities of divisors, restricting Cartier multiples
in the indicated rational frames. In particular
$(K_U+T)|_T=K_T+\Delta_0$ with
$0\le\Delta_0=\Diff_P(0)|_T<1$. Since $\gamma$ is finite,
$-(K_P+\Delta_P)$ is ample over $Y$.

\begin{lemma}\label{b:rational}
The surface $Y$ has rational singularities. On every resolution
$h\colon W\to Y$ isomorphic over $T$, an $h$-nef line bundle
is generated by sections and has vanishing $H^1$. If numerically
trivial over $Y$, it is trivial.
\end{lemma}

\begin{proof}
Choose a resolution $g\colon V\to P$ with $K_V$ nef over $P$
by \cite[Theorem~2.25, with zero boundary]{Kol}. Put
$D=g^*(K_P+\Delta_P)=K_V+\Gamma$. Since
$K_V+g_*^{-1}\Delta_P-D$ is $g$-nef, negativity applied to
$\Gamma-g_*^{-1}\Delta_P$ gives $\Gamma\ge0$. Its coefficients
are less than one by \eqref{b:adjunction}. Write $\Gamma=H+G$
with $G$ its exceptional part over $Y$. Then $H$ and $-D$ are
nef over $Y$. Thus
\[
                       0=K_V+(H-D)+G
\]
gives $R^1(bg)_*\OO_V=0$ by \cite[Theorem~10.4(3a)]{Kol},
since the exceptional fiber is connected. The rest follows
from \cite[Definition~10.7 and Proposition~10.9(1),(2)]{Kol}.
A neighborhood of the closed fiber is the whole space by
properness over a local base.
\end{proof}

\begin{lemma}[Numerical descent]\label{b:descent}
In Theorem~\ref{main:pl}, if $N$ is Cartier and $N\equiv_Z0$,
then $p^ef_*N$ is Cartier and $p^eN=f^*(p^ef_*N)$ for some $e$.
Consequently every rational Weil divisor $D$ on $X$ has the form
\[
       D=\alpha_D S+f^*D_Z,\qquad
       \alpha_D=\frac{D\cdot C}{S\cdot C},
\]
where $D_Z$ is $\Q$-Cartier and $C$ is any contracted curve.
\end{lemma}

\begin{proof}
Work first over $\Spec R$. The bundle $\mathcal N=\OO_X(N)$
pulls back trivially to a resolution of $P$ by Lemma~\ref{b:rational},
hence to $P$ by the projection formula. A $p$-power of this
trivialization descends to $S$ by Lemma~\ref{ch:hull}. Choose $a>0$
with $aS$ Cartier. Replacing $\mathcal N$ by a further $p$-power,
we may suppose it trivial on $aS$, since a sufficiently high
Frobenius on $aS$ factors through its reduction. For $q=p^e$
the $q$-power Frobenius on $qaS$ factors through $aS$, so
$\mathcal N^q$ is trivial on $qaS$. Now $\mathcal N(-aS)$ is ample
over $\Spec R$. For $q\gg0$ Serre vanishing lifts a frame on
$qaS$ to $X$. It has no zeros by properness, since the closed
fiber is supported in $S$.

Taking a common exponent at the finitely many exceptional images
proves the Cartier assertion by pushing down local principal
divisors. The pullback equality follows by smallness. Finally,
$D-\alpha_D S\equiv_Z0$ since $\rho(X/Z)=1$. Apply the first
assertion to a Cartier multiple.
\end{proof}

\subsection{Saturation}

Work again over $\Spec R$. By Lemma~\ref{b:descent} we have
$K_X+S\sim_\Q\beta S$, where $\beta=\alpha_{K_X+S}$. Since
$\alpha_A>0$ we may choose
\begin{equation}\label{b:multiple}
      Q=\ell A\sim rS,\qquad \ell,r\in\Z_{>0},\quad
      \ell>1,\quad r>\beta ,
\end{equation}
with $Q$ and $rS$ Cartier. The coefficient of $Q$ at $S$ is zero.
Write $Q_P=Q|_P$, and similarly for its pullbacks. For $i\ge1$
consider the following submodules of $k(T)$
\[
 \begin{aligned}
 C_i&=\im\bigl(H^0(X,\OO_X(iQ))\to H^0(T,\OO_T(iQ_T))\bigr),\\
 \widehat C_i&=\{s\in k(T)\mid s^{p^e}\in C_{ip^e}
                                          \text{ for some }e\ge0\}.
 \end{aligned}
\]
Taking common powers shows that the $\widehat C_i$ are $R_S$-modules
and $\widehat C_i\widehat C_j\subseteq\widehat C_{i+j}$.
They lie in $H^0(P,\OO_P(iQ_P))$ by dividing the order inequalities
for a lifting power. Thus they are finite over $R_S$ by properness.
Already $C_i$ generates $\OO_T(iQ_T)$ since $f$ is an isomorphism
over $U$ and the base is affine.

Take a resolution $\nu\colon W\to P$, isomorphic over $T$,
principalizing the base ideal of $\widehat C_i$. Call the curves
exceptional for $h=b\nu$ vertical. Write
\begin{equation}\label{b:moving}
  K_W+\Theta=\nu^*(K_P+\Delta_P),\qquad M_i=iQ_W-G_i,
\end{equation}
where $G_i$ is the fixed divisor, so $G_i\ge0$ is vertical and
the rational functions in $\widehat C_i$ generate $\OO_W(M_i)$.
We take $W$ such that the vertical curves together with
$\Supp\Theta$ have simple normal crossings.

\begin{proposition}[Saturation]\label{b:saturation}
For $1\le j\le i$ we have
\[
  H^0\left(W,\OO_W\left(\left\lceil\tfrac ji M_i-\Theta\right\rceil
                \right)\right)\subseteq\widehat C_j .
\]
\end{proposition}

In other words, $H^0(W,\OO_W(L))\subseteq\widehat C_j$ for every
integral $L$ for which all coefficients of $\Theta+L-(j/i)M_i$
are less than one. We first choose a divisor in the moving system.
The pencil used here may be inseparable.

\begin{lemma}\label{b:pencil}
Two members of $\widehat C_i$ generate $\OO_W(M_i)$. Moreover,
for $m=\max(\{1\}\cup\{M_i\cdot E\mid E\text{ a vertical prime}\})$
and every $N\ge1$, we can choose nonzero
$w_1,\ldots,w_N\in\widehat C_i$ such that
\[
          Z_N=\sum_{a=1}^N(M_i+\divi_W w_a)
          \quad\text{satisfies}\quad (W,Z_N/m)\text{ lc}.
\]
\end{lemma}

\begin{proof}
A general $k$-linear combination of module generators has no
vertical component in its zero divisor. Take a second combination
avoiding the finitely many zeros of the first on the closed fiber.
By properness the two generate. If the first is a frame, repeat it.
Otherwise choose $N$ distinct members of this pencil omitting the
finitely many containing vertical curves. Their zero divisors
are disjoint.

By properness every closed point $x$ of $W$ lies on the closed
fiber, hence on some vertical curve $E$, since this fiber is
connected and contains a curve. The curve $E$ is smooth. Restricting
the local equation of the unique member $D$ through $x$, if any,
to $E$ gives
\[
     \mult_x Z_N=\mult_x D\le (D\cdot E)_x\le M_i\cdot E\le m.
\]
In particular all prime coefficients are at most $m$.
On blowing up a point the total intersection of the strict
transform with the exceptional line equals the old multiplicity.
Thus the same bound holds for successive strict transforms.
By the blowup formula every new exceptional coefficient in the
crepant pullback of $(W,Z_N/m)$ is at most zero. This proves
log canonicity.
\end{proof}

The following criterion allows us to use a single section $g$ to
test the lifting of a power of $s$.

\begin{lemma}\label{b:lifting}
Fix $j\geq1$ and put $D=jQ$, $M=K_U+T-D|_U$. Let
$0\ne s\in H^0(T,\OO_T(D_T))$. Suppose for some integer $d>0$ that
$dM$ is Cartier and $g\in H^0(U,\OO_U(-dM))$ has nonzero
restriction $g_T$. Define $\Lambda$ by
\begin{equation}\label{b:signed}
           K_Y+\Lambda=d^{-1}\divi_Y(g_T)-\divi_Y(s).
\end{equation}
If $(Y,\Lambda)$ is sub-klt, then $s\in\widehat C_j$.
\end{lemma}

\begin{proof}
Here sub-klt means that all log discrepancies are positive.
By \eqref{b:multiple}, $-M\sim_\Q(jr-\beta)T$ and
$K_U-M\sim_\Q(jr-1)T$. Thus \eqref{a:ray} holds with
$\rho=(jr-1)/(jr-\beta)\ge0$. We verify Proposition~\ref{a:cover}
for the coboundary $\delta(s)\in H^1(U,\OO_U(D-T))$.

Put $H=d^{-1}\divi_U(g)\ge M$. Choose $c\in\mathfrak m$ nonzero
on $T$ and a rational $\epsilon>0$ sufficiently small that
$(Y,\Lambda+\epsilon\divi_Y(c_T))$ is still sub-klt, as may be
checked on a log resolution. Put
\[
 H'=H+\epsilon\divi_U(c),\qquad
 P'=(K_Y+\Lambda+\epsilon\divi_Y(c_T))|_T=H'|_T-\divi_T(s).
\]
Choose $n$ by Proposition~\ref{a:surface} for this pair.

For all sufficiently large integers $q$ the map induced by inclusion
\begin{equation}\label{b:annihilator}
 H^1(U,\mathcal G_n(qH))\longrightarrow H^1(U,\mathcal G_n(qH'))
\end{equation}
is zero. Indeed the divisors $\lfloor iqH\rfloor$ for
$1\le i\le n$ belong to finitely many linear equivalence classes,
by reducing $iq$ modulo $d$. By Lemma~\ref{a:duality} a fixed
power $c^a$ kills all $H^1(U,\OO_U(\lfloor iqH\rfloor))$.
Since $\divi_U(c)\ge0$, we may regard $[c^a]$ as an endomorphism
of $\mathcal G_n(qH)$ by inclusion. On the $i$-th quotient it
acts by $c^{ai}$. It therefore takes the image in cohomology
of each filtered term into that of the next, so $[c^{na}]$ kills
the source of \eqref{b:annihilator}. For $q\epsilon\ge na$ the
inclusion factors through $\mathcal G_n(qH+na\divi_U(c))$.
Identifying this sheaf with $\mathcal G_n(qH)$ by $[c^{na}]$
proves the assertion.

For $\eta\in H^1(U,\mathcal G_n(M))$ let $\xi$ be its image under
the maps induced by
\[
 \mathcal G_n(M)\subseteq\mathcal G_n(H)\subseteq\mathcal G_n(H')
   \longrightarrow\mathcal G_n(H'|_T)
   \xrightarrow{[s]}\mathcal G_n(P').
\]
The map to $\mathcal G_n(H'|_T)$ is reduction at the generic point
of $T$, where
$g,c$ have order zero. For $u\in\OO_U(\lfloor lH'\rfloor)$
the requisite order bounds follow by restricting the regular
function $u^N g^{Nl/d}c^{Nl\epsilon}$ for divisible $N$.
The same maps with divisors multiplied by $q=p^e$ and $s$ replaced
by $s^q$ take $F^e\eta$ to $F^e\xi$. Thus $F^e\xi=0$ for $e\gg0$
by \eqref{b:annihilator}.

On $\OO_U(M)$ the reduction above is the residue map twisted by
$-D$, by our choice of rational forms. Indeed both agree at the
generic point of $T$ and the residue takes values in $\omega_T(-D_T)$.
Proposition~\ref{a:surface} therefore gives
\[
                   s\operatorname{res}(r_1\eta)=0
                                 \quad\text{in }H^1(T,\omega_T).
\]
Since $U$ is normal of local dimension at most two, it is
Cohen--Macaulay. Thus dualizing the ideal sequence of $T$ gives
\[
     0\to\omega_U\to\OO_U(K_U+T)\to\omega_T\to0
\]
even when $T$ is not Cartier \cite[(4.1.1)--(4.1.2) and the observation following (4.1.2)]{Kol}.
The connecting map sends the above product to
$\delta(s)\smile r_1\eta$. Indeed for local lifts $s_a$ of $s$ and
a cocycle $\eta_{ab}$ representing $r_1\eta$ the differential of
$s_a\eta_{ab}$ is $(s_b-s_a)\eta_{bc}$. Proposition~\ref{a:cover}
now kills $\delta(s)$ on a cover. Corollary~\ref{a:power} lifts
a $p$-power of $s$ to $U$, hence to $X$ by normality and smallness.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{b:saturation}]
Put
\[
 L=\left\lceil\tfrac ji M_i-\Theta\right\rceil,\qquad
 \Phi=\Theta+L-\tfrac ji M_i=\left\{\Theta-\tfrac ji M_i\right\}.
\]
Then $\Phi$ has simple normal crossings support since $M_i/i$ is
integral away from the vertical curves. Moreover $L|_T=jQ_T$
since the horizontal coefficients of $\Theta$ belong to $[0,1)$.
Take a nonzero section $s$ of $L$ and put $D_s=L+\divi_W(s)$.
In the notation of Lemma~\ref{b:lifting} we have
\[
      -M=(iaQ+B)|_U,\qquad a=(j-1/\ell)/i>0.
\]
In Lemma~\ref{b:pencil} take $N$ so large that $\lambda=am/N<1$
and all coefficients of $\Phi$ are less than $1-\lambda$.
Take $d$ sufficiently divisible that $dM,dB$ are Cartier and
$da/N$ is a multiple of a lifting power of each $w_\nu$.
Multiply lifts of the $w_\nu^{da/N}$ and the canonical section
of $dB$ to obtain a section $g$ of $-dM$. As a rational function
$g_T=\prod_\nu w_\nu^{da/N}$.

The right side of \eqref{b:signed} pulls back directly, giving
\begin{align*}
 h^*(K_Y+\Lambda)
    &=\tfrac aN Z_N-aM_i-D_s+L\\
    &=K_W+\Phi-\tfrac{G_i}{i\ell}+\tfrac aN Z_N-D_s .
\end{align*}
The boundary on $W$ is bounded above by
\[
           (1-\lambda)\frac{\Phi}{1-\lambda}
                          +\lambda\frac{Z_N}{m}.
\]
This is a convex combination of a klt and an lc boundary with
positive weight on the former. Thus $(Y,\Lambda)$ is sub-klt
and Lemma~\ref{b:lifting} gives the assertion.
\end{proof}

\subsection{The moving parts}

We first show that all moving parts are determined on a single
resolution, as in
\cite[Theorem~2.4.6 and Corollary~2.4.9]{Corti} and \cite[Lemma~4.4]{HX}.
For the attainment of the limiting divisor compare
\cite[Lemmas~2.4.12--2.4.15]{Corti} and
\cite[Lemma~4.10 and Corollary~4.11]{HX}.
Here we apply saturation to two complementary divisors.

\begin{lemma}\label{b:one}
There is a single resolution $W_0\to P$ as in \eqref{b:moving}
for all $i$.
\end{lemma}

\begin{proof}
By Lemma~\ref{ch:count} applied to $(P,\Delta_P)$ before
localization, only finitely many exceptional places of log
discrepancy at most one have center over the closed point of $Y$.
Choose a resolution $W_0$ displaying these places, with the
vertical curves and the support of the crepant boundary having
simple normal crossings. After resolving $P$ this requires only
point blowups over the closed fiber. Thus every further point
blowup introduces a strictly negative crepant coefficient.

For fixed $i$ principalize the base ideal on $W_0$ by a shortest
sequence of point blowups. Such a sequence exists by resolving
the normalized blowup of the ideal and factoring the morphism between
regular surfaces \cite[Tag~0C5R]{Stacks}. Suppose the last
blowup $\pi\colon W\to W'$ has exceptional curve $E$. Then
$M_i\cdot E\ge1$. Indeed $M_i$ is generated, and equality
$M_i\cdot E=0$ would give $M_i=\pi^*\pi_*M_i$. Its generating
sections would descend and generate on $W'$, since a common zero
would pull back to common zeros. The base ideal would therefore
already be invertible on $W'$.

Since $E^2=-1$, the divisor $M_i+E$ is nef over $Y$, hence
generated by Lemma~\ref{b:rational}. The coefficient of $E$ in
$\Theta$ is negative, so Proposition~\ref{b:saturation} with
$j=i$ gives
\[
 H^0(W,\OO_W(M_i+E))\subseteq\widehat C_i
                         \subseteq H^0(W,\OO_W(M_i)).
\]
This contradicts generation at the generic point of $E$.
\end{proof}

On $W_0$ we have $\widehat C_i=H^0(W_0,\OO_{W_0}(M_i))$ by
Proposition~\ref{b:saturation} with $j=i$. Multiplying generators
at the generic points of the prime divisors gives $M_{i+j}\ge M_i+M_j$.

\begin{proposition}\label{b:attainment}
There is an integer $N$ such that for every $i>N$ one has
$M_i=M_j+M_{i-j}$ for some $0<j<i$. In particular for
$d=\operatorname{lcm}(1,\ldots,N)$,
\[
            M_i/i\le M_d/d\quad(i\ge1),\qquad
            M_{nd}=nM_d\quad(n\ge1).
\]
\end{proposition}

\begin{proof}
Write $E_1,\ldots,E_s$ for the vertical primes on $W_0$.
Choose an integer $b>0$ such that if $e=\sum e_a E_a$ and
$|e_a|<1/b$ for all $a$, then $|e\cdot E_a|<1$ for every $a$
and $\Theta\pm e$ have coefficients less than one.
Put $N=b^s$.

Suppose $i>N$. The horizontal part of $M_i/i$ is integral.
Of the $N+1$ vectors of fractional parts of the vertical
coefficients of $lM_i/i$, $0\le l\le N$, two lie in the same
half-open cube of side $1/b$ in the usual subdivision of
$[0,1)^s$. Taking their difference gives $0<j\le N$ and $e$
as above with
\[
           L=\frac ji M_i+e,\qquad
           L'=\frac{i-j}{i}M_i-e
\]
integral. Both are nef over $Y$, since their intersection
numbers with the $E_a$ are integers greater than $-1$.
They are therefore generated by Lemma~\ref{b:rational}.
Saturation applied to $L$ and $L'$ gives $L\le M_j$ and
$L'\le M_{i-j}$ by generation at the generic points of the
prime divisors. Consequently
\[
            M_i=L+L'\le M_j+M_{i-j}\le M_i.
\]
Thus every $M_i$ is a sum of moving parts of degrees at most
$N$, the degrees adding to $i$. For $j\le N$ we have
$M_j\le (j/d)M_d$ by superadditivity. Summing gives the first
inequality, and superadditivity gives the reverse one in degrees
divisible by $d$.
\end{proof}

\subsection{Finite generation in all degrees}

\begin{proposition}\label{b:algebra}
Over $\Spec R$ let $t$ be the canonical section of $S$ in degree
one. There are two sections $v_0,v_1$ of the same positive degree
such that
\[
              \mathcal B=\bigoplus_{m\ge0}H^0(X,\OO_X(mS))
      \quad\text{is a finite module over}\quad R[t,v_0,v_1].
\]
\end{proposition}

\begin{proof}
At the generic point $\eta_S$ of $S$ put
$V=\OO_X(S)\otimes k(\eta_S)$. Consider restriction to this point,
cf.\ \cite[Lemma~2.3.6 and its proof]{Corti}, and write
\[
 \mathcal C=\im\left(\mathcal B\longrightarrow
                               \operatorname{Sym}_{k(S)} V\right).
\]
This is a graded domain with $\mathcal C_0=R_S$. The kernel in
degree $m>0$ is $t\mathcal B_{m-1}$ by the order condition at $S$.
Fix an isomorphism $\OO_X(rS)\simeq\OO_X(Q)$ by \eqref{b:multiple}.
Its powers identify $\mathcal C_{ri}$ with $C_i$ compatibly with
products, since sections on $T$ are determined at its generic point.

Choose $d$ as in Proposition~\ref{b:attainment} and
$s_0,s_1\in\widehat C_d$ generating $\OO_{W_0}(M_d)$ by
Lemma~\ref{b:pencil}. Take a common power $q$ of $p$ with
$s_i^q\in C_{qd}$. For $a=rqd$ and $\mathcal L=\OO_{W_0}(qM_d)$
we have inclusions of graded algebras
\[
 G=R_S[s_0^q,s_1^q]\subseteq
 \mathcal C^{(a)}=\bigoplus_{n\ge0}\mathcal C_{na}
                \subseteq\bigoplus_{n\ge0}H^0(W_0,\mathcal L^n)
\]
since $M_{nqd}=nqM_d$ for $n>0$. Here the $s_i^q$ have degree one.
The latter algebra is a finite $G$-module. Indeed for $n\ge2$
the pencil sequence
\[
  0\to\mathcal L^{n-2}\to(\mathcal L^{n-1})^{\oplus2}
            \xrightarrow{(s_0^q,s_1^q)}\mathcal L^n\to0
\]
is exact on sections by Lemma~\ref{b:rational}. Thus degrees
zero and one suffice, both finite over $R_S$ by properness.

Since $G$ is Noetherian, $\mathcal C^{(a)}$ is finite over $G$.
In each nonzero module
$U_h=\bigoplus_{n\ge0}\mathcal C_{na+h}$, $0<h<a$, choose a
nonzero homogeneous $c$. Multiplication by $c^{a-1}$ embeds
$U_h$ into $\mathcal C^{(a)}$ since $\mathcal C$ is a domain.
Thus $\mathcal C$ is finite over $G$.

Lift $s_i^q$ to $v_i\in\mathcal B_a$. Choose homogeneous lifts
$z_j$ of $G$-module generators of $\mathcal C$, including $1$.
Given $v\in\mathcal B_m$ for $m>0$, express its image in terms of
the images of the $z_j$. Lift the coefficients using $R\to R_S$
and $v_0,v_1$. Subtracting the resulting homogeneous combination
leaves a member of $t\mathcal B_{m-1}$. Since $\mathcal B_0=R$,
induction on $m$ proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main:pl}]
For real $B$ take a rational boundary $B'\le B$ sufficiently
close that $-(K_X+S+B')$ remains ample over $Z$. The new pair
is plt and the conclusions of Lemma~\ref{b:descent} and
Proposition~\ref{b:algebra} are independent of this choice.

By smallness $f_*\OO_X(mS)=\OO_Z(mS_Z)$. At the finitely many
exceptional images Proposition~\ref{b:algebra} gives a common bound
on the degrees needed to generate the stalks of $\mathcal R$.
Elsewhere we can use a Cartier index of $S$. Thus the coherent
pieces up to the larger bound generate $\mathcal R$, as may be
checked on stalks. By \cite[Remark~6.1 and Lemma~6.2]{KM},
\[
            f^+\colon X^+=\Proj_Z\mathcal R\longrightarrow Z
\]
is small and projective birational, $X^+$ is normal and $S^+$
is $\Q$-Cartier and ample over $Z$.

For every prime $D^+$ with transform $D$ on $X$, smallness and
Lemma~\ref{b:descent} give
$D^+=\alpha_D S^++(f^+)^*D_Z$. Hence $X^+$ is $\Q$-factorial
and $\rho(X^+/Z)\le1$. Equality holds since otherwise $f^+$
would be an isomorphism and $S=f^*S_Z$ numerically trivial
over $Z$. By linearity the same formula holds for the original
$A$, so $A^+$ is ample over $Z$ since $\alpha_A>0$.
By Lemma~\ref{pre:comparison} log discrepancies do not decrease.
Smallness identifies the exceptional valuations, so the new pair
is plt.
\end{proof}

\section{Big log canonical divisors}\label{c:section}

\begin{theorem}\label{c:program}
Let $(X,B)$ be a projective $\Q$-factorial klt threefold with
rational boundary. If $K_X+B$ is big, a $(K_X+B)$-MMP exists
and every such program ends with a good minimal model.
\end{theorem}

We first construct the contractions and flips for which some
component of the round down is negative on the extremal ray.
Adjunction gives a length bound for these rays and special
termination suffices for the corresponding programs. Two such
programs will give the general flip. For termination we shall
count certain exceptional divisors over terminalizations.

\subsection{Birational contractions}

We work over a quasi-projective base $T$. We recall the base point
free theorem for big divisors.

\begin{proposition}\label{c:bigbpf}
Let $(X,B)$ be a $\Q$-factorial klt threefold projective over $T$.
Let $L$ be a nef and big $\Q$-Cartier divisor over $T$ such that
$L-(K_X+B)$ is nef and big over $T$. Then $L$ is semiample over
$T$. In particular, if $K_X+B$ is rational, nef and big over $T$,
it is semiample over $T$.
\end{proposition}
\begin{proof}
This is \cite[Theorem~H(a) and Theorem~9.17]{BMPSTWW}, with
$R=k$ in Setting~9.1. For $L$ big there is no restriction on the
characteristic. For each flipping contraction in the relative program
of \cite[Theorem~9.15]{BMPSTWW} the round down contains an ample
and an anti-ample component. Thus the flips of
\cite[Proposition~8.27]{BMPSTWW} suffice. For the last assertion take $L=2(K_X+B)$.
\end{proof}

For an ample Cartier divisor $H$ over $T$ put
$\Sigma=\NE(X/T)\cap\{H=1\}$.

\begin{lemma}\label{c:isolate}
Let $R$ be a rational extremal ray whose point on $\Sigma$ is isolated
among its extreme points. There is a nef $\Q$-Cartier divisor $L$
over $T$ vanishing on $R$ and bounded below by a positive constant
on the other extreme points. For $m\gg0$, $mL-P$ is ample over $T$ if $P\cdot R<0$,
and nef with zero face $R$ if $P\cdot R=0$.
\end{lemma}
\begin{proof}
By extremality the compact convex hull of the closure of the
other extreme points misses $R$. Strict separation on $H=1$
gives a linear form vanishing on $R$ and positive on this hull.
Approximate it by a rational form in $R^\perp$. Take $L=0$ if the hull is empty. Now bound $P$
on $\Sigma$ and apply the ampleness criterion.
\end{proof}

\begin{lemma}\label{c:birational}
Let $(X,B)$ be a $\Q$-factorial dlt threefold projective over $T$
and put $D=K_X+B$. Suppose $R$ as in Lemma~\ref{c:isolate}
is negative on $D$ and on a prime $S$. Then $R$ has a semiample
rational support $L$ with $L-D$ ample over $T$. Its contraction
$f\colon X\to Z$ is birational onto a normal variety projective
over $T$ and for every $\Q$-Cartier divisor $M$ trivial on $R$
\begin{equation}\label{c:descent}
               M\sim_\Q f^*M_Z
               \quad\text{for some $\Q$-Cartier divisor $M_Z$.}
\end{equation}
If $f$ contracts a divisor then $Z$ is $\Q$-factorial.
\end{lemma}
\begin{proof}
Take $L$ as in Lemma~\ref{c:isolate} and scale it so that $L-D$
is ample over $T$. For a $\Q$-Cartier divisor $M$ trivial on $R$
and $m\gg0$, $P=mL+M$ is nef with zero
face $R$, and $P-S$ and $P-D$ are ample over $T$. In particular
$P$ is big over $T$. For $0<\epsilon\ll1$ the pair
$(X,(1-\epsilon)B)$ is klt and $P-D+\epsilon B$ is still ample.
Apply Proposition~\ref{c:bigbpf} to obtain semiampleness of $P$.

Taking $M=0$ gives $f$ by Stein factorization with $\rho(X/Z)=1$
by Lemma~\ref{pre:face}. In general the morphism given by $P$
contracts every curve in each connected fiber of $f$, hence
factors through $f$. This proves \eqref{c:descent}.

Every contracted curve lies in $S$. Thus $f$ is birational and
$S$ is the only possible exceptional prime. If $S$ is contracted,
add a rational multiple of it to the strict transform of any
prime on $Z$ to make the sum trivial on $R$. Pushing down
\eqref{c:descent} proves $\Q$-factoriality.
\end{proof}

\begin{lemma}\label{c:floor}
Let $(X,B)$ be a $\Q$-factorial dlt threefold projective over $T$.
Let $R$ be a $(K_X+B)$-negative extremal ray of $\NE(X/T)$
with $S\cdot R<0$ for some component $S$ of $\lfloor B\rfloor$.
Then $R$ is generated by a rational curve $C$ with
$0<-(K_X+B)\cdot C\le3$. Its contraction exists
and the divisorial contraction or flip gives a $\Q$-factorial dlt
pair.
\end{lemma}
\begin{proof}
Write $D=K_X+B$ and $j\colon S^\nu\to X$ for the normalization
followed by inclusion. The cone $\NE(X/T)$ is the sum of
$j_*\NE(S^\nu/T)$ and the closed cone generated by curves not
contained in $S$. Indeed every curve in $S$ lifts up to a multiple,
and compactness of the slices for $j^*H$ and $H$ gives closedness
of the sum. Since $S$ is nonnegative on the second cone, the
preimage of $R$ in the surface cone is a nonzero face.
By adjunction $j^*D$ is a log canonical
surface adjoint. Apply \cite[Proposition~6.3]{Tanaka} to an extremal
ray of this face. The image of its rational generator is rational
by L\"uroth's theorem, and its length is divided by the degree.
Near $R$ on $\Sigma$ we have $S<0$ and $D<-\epsilon$ for some
$\epsilon>0$. Thus all extreme points there have generators of
$H$-degree at most $3/\epsilon$, proving isolation.

Now apply Lemma~\ref{c:birational}, cf.\ \cite[Lemma~2.4]{GNT}.
If the contraction is small, put
$B'=B-\epsilon(\lfloor B\rfloor-S)$ with $0<\epsilon\ll1$.
Then $(X,B')$ is plt, since each exceptional lc place of $(X,B)$
has center in at least two components of the round down.
Theorem~\ref{main:pl} gives the flip. This is also the $D$-flip by
Lemma~\ref{pre:comparison}. In both cases discrepancy comparison
preserves dlt.
\end{proof}

Recall that a birational contraction is a birational map whose
inverse contracts no divisors. Under such a map of $\Q$-factorial
models over $T$, numerical equivalence over $T$ is preserved by
pushforward. Indeed, for $M\equiv_T0$ the difference
$p^*M-q^*M'$ on a common resolution is $q$-exceptional and
$q$-numerically trivial, hence zero by negativity. Lifting curves
gives $M'\equiv_T0$. In particular a small map identifies the
numerical divisor spaces over $T$.

\begin{lemma}\label{c:floorprogram}
Let $(X,B)$ be a $\Q$-factorial dlt threefold projective over $T$.
Suppose on each successive model every $(K+B)$-negative extremal
ray over $T$ is negative on a component of the round down. Then
the MMP over $T$ exists and terminates with $K+B$ nef over $T$.

If $B$ is rational, one can run the program over $T$ with scaling
of a rational divisor $C$ whenever $K_X+B+t_0C$ is nef over $T$
for some $t_0>0$. Each positive scaling number is rational and
attained. Here it suffices to check the hypothesis along the program
with scaling.
\end{lemma}
\begin{proof}
If nefness fails, take an extreme point minimizing the adjoint
on a compact slice. Apply Lemma~\ref{c:floor} to its ray.
Divisorial steps lower the Picard number and flips preserve it.
Infinitely many steps would thus give a sequence of flips meeting the round down,
contrary to Theorem~\ref{ch:special}.

For scaling put $D=K_X+B$. If $D$ is not nef, the least nef
parameter is
\[
                \sup_\Gamma \frac{-D\cdot\Gamma}{C\cdot\Gamma},
\]
taking on each negative ray a generator as in Lemma~\ref{c:floor}.
Indeed $C\cdot\Gamma>0$, and on the other rays we interpolate
with $t_0$. Above any positive lower bound for the quotient both
degrees are bounded with bounded denominators on this model.
Thus the supremum is attained, and the corresponding adjoint
stays nef after the step by Lemma~\ref{pre:comparison}. On the
next model use this positive parameter in place of $t_0$.
\end{proof}

\subsection{Flips and extractions}

\begin{proposition}\label{c:flip}
Let $f\colon X\to V$ be a small birational contraction of relative
Picard number one from a $\Q$-factorial klt threefold. If $(X,B)$
is lc and $-(K_X+B)$ is ample over $V$, the flip exists and has
$\Q$-factorial source of relative Picard number one over $V$.
\end{proposition}
\begin{proof}
By Lemma~\ref{pre:comparison} it suffices to treat a rational klt
boundary. Decrease $B$ slightly and approximate rationally,
preserving negativity.

Following \cite[Theorem~6.3]{Birkar}, cf.\ \cite[Theorem~3.15]{GNT},
choose a prime $S$ negative over $V$. Indeed for $J$ ample Cartier,
$f_*\OO_X(-J)$ has rank one, so an ample twist from $V$ gives
a section and some component of its divisor will do. Write
$D=K_X+B\equiv_V aS$, $a>0$ rational, and $b=\mult_S B$.
Resolve $(X,B+S)$ by $g\colon W\to X$ and write $B_W$
for the transform of $B$ plus the reduced exceptional divisor.
With $S_W$ the transform of $S$,
\[
 K_W+B_W\equiv_V aS_W+E,\qquad
 E=K_W+B_W-g^*D+a(g^*S-S_W).
\]
By klt, $E\ge0$ with support exactly the exceptional primes.

Raise the coefficient of $S_W$ to one and run the MMP over $V$.
The adjoint is numerically equivalent to $(a+1-b)S_W+E$, supported
on the round down. Thus Lemma~\ref{c:floorprogram} applies. On the
last model return the coefficient to $b$ and run the MMP with
scaling of $(1-b)S$. As long as a positive parameter gives a nef
adjoint, each ray negative at zero is positive on $S$, hence negative
on $E$. Lemma~\ref{c:floorprogram} applies again, giving $X^+$
with $D^+=K_{X^+}+B^+$ nef over $V$, where $B^+$ is the
pushforward of $B_W$.

Every prime on $X$ survives since it dominates a prime on $V$.
Thus on a common resolution $p\colon U\to X$, $q\colon U\to X^+$
the difference $p^*D-q^*D^+$ is $p$-exceptional and anti-nef over $X$,
hence effective. At any surviving exceptional prime $P$ of $g$
its coefficient would be $-A(P,X,B)<0$. Thus $X\dashrightarrow X^+$ is small and identifies
$N^1(X/V)$ with $N^1(X^+/V)$. In particular $D^+$ is nef and
nonzero in a one-dimensional numerical space, hence ample over $V$.
\end{proof}

\begin{lemma}\label{c:extract}
Let $(X,B)$ be a klt threefold pair. For any subset of the
exceptional places $P$ with $A(P,X,B)\le1$ there is a projective
birational morphism $h\colon Y\to X$ extracting precisely this
subset, with $Y$ $\Q$-factorial and
\[
                   K_Y+B_Y=h^*(K_X+B),\qquad B_Y\ge0 .
\]
Taking all such places gives a terminalization.
\end{lemma}
\begin{proof}
The set is finite by Lemma~\ref{ch:count}. As in the proof of
\cite[Lemma~7.7]{Birkar}, take a log resolution $g\colon W\to X$
displaying the chosen primes. In the crepant boundary give all
other exceptional primes coefficient one. The resulting boundary
$\Theta$ satisfies
\[
                        K_W+\Theta=g^*(K_X+B)+G
\]
with $G$ effective and supported precisely on the unwanted primes.
The equality persists under the MMP over $X$, so
Lemma~\ref{c:floorprogram} applies. Only components of $G$ can be
contracted. At the end $G_Y$ is exceptional and nef over $X$, hence
zero. The last assertion follows by crepancy.
\end{proof}

\subsection{Flips along a fixed boundary}

Write $a(v)=A(v)-1$. At each flip the discrepancy of every place
centered on a flipping or flipped curve increases strictly.
If the curve lies in the boundary, we shall find such a place
with old or new value in a fixed finite set. At a singular generic point we work on the local
surface, whose residue field need not be perfect.

\begin{lemma}\label{pre:fixed}
In a sequence of flips of a $\Q$-factorial klt threefold pair
$(X_i,B_i)$ over $T$, consider the minimal regular resolutions at the
generic points of curves in $\operatorname{Sing}X_i$. The log
discrepancies of their exceptional curves belong to a fixed
finite subset of $(0,1]$.
\end{lemma}
\begin{proof}
On such a resolution write $F_j$ for the exceptional curves,
$A_j$ for their log discrepancies and $B'$ for the strict transform
of the boundary. The canonical divisor is relatively nef
\cite[Theorems~2.25 and~10.5]{Kol}, so $A_j\le1$ by negativity.
Spreading out the $F_j$ gives places over $X_i$ with the same
log discrepancies since the crepant equality localizes. By Lemmas~\ref{ch:count}
and~\ref{pre:comparison} they belong to a fixed finite set of
places. In particular their number is bounded and $A_j\ge\epsilon$
for a fixed $\epsilon>0$.

Over the residue field $\kappa$, adjunction gives
\[
 A_jF_j^2=\deg_\kappa\omega_{F_j}+B'\cdot F_j+
            \sum_{l\ne j}(1-A_l)F_l\cdot F_j .
\]
Divide row $j$ by $r_j=\dim_\kappa H^0(F_j,\OO_{F_j})$, as in
\cite[\S~2.26]{Kol}. Degrees of line bundles become integers
over the field of constants. By duality the canonical term is now
$2h^1(F_j,\OO_{F_j})/r_j-2$. This is even since the field of
constants acts on $H^1$, and negative by the equation, hence $-2$.
Thus $c_j=-F_j^2/r_j\le2/\epsilon$. By negative definiteness \cite[Theorem~10.1]{Kol} the
integers $u_{jl}=F_jF_l/r_j$ for $j\ne l$ satisfy
$u_{jl}u_{lj}<c_jc_l$, and are positive in pairs or both zero.
The matrices are therefore bounded and invertible. Also
$B'\cdot F_j/r_j\le2$ is a sum of fixed positive coefficients with
nonnegative integral multiplicities, giving only finitely many
right hand sides.
\end{proof}

For the first assertion of Proposition~\ref{c:termination} in the
klt case compare \cite[Proposition~2.15]{HW} and
\cite[Theorem~9.8]{BMPSTWW}. We give a proof using an integral
version of the difficulty of
\cite[Definition~2.3 and Theorem~2.15]{AHK}.
Even on a smooth threefold, blowing up curves in a smooth boundary
component of coefficient $b>0$ gives infinitely many places of
discrepancy $1-b$. On a terminalization we count only over a
closed subset of codimension at least two. A term for each boundary
surface will make the result independent of this subset.

Fix $0<\alpha<1$ and put $t=1-\alpha$. Set
\[
 w(a)=\#\{n\ge1\mid nt\le1-a\}+\#\{n\ge1\mid nt<1-a\},
 \qquad W(b)=\sum_{k\ge1}w(k(1-b)).
\]
Here $n,k$ are integers. The weight $w$ is nonincreasing, equal to
one at $\alpha$, at least two below $\alpha$ and zero above it.
Thus it detects a strict increase either from or to $\alpha$.
Also $W$ is finite and nondecreasing for $0\le b<1$. For $x_i\ge0$,
\[
             w(1-\textstyle\sum_i x_i)\ge\sum_i w(1-x_i).
\]
Indeed, for each relation add the largest admissible integers
for the nonzero terms.

\begin{lemma}\label{c:difficulty}
Let $(Y,\sum b_jS_j)$ be a $\Q$-factorial terminal threefold pair projective
over $T$, with $0<b_j<1$. Choose a closed subset $Z$ of dimension
at most one such that $U=Y\setminus Z$ is smooth and the
$S_j|_U$ are smooth and disjoint. Let $H_j\to S_j$ be resolutions
isomorphic over $U$, and let $e_j(Z)$ count the prime curves on
$H_j$ mapping into $Z$. Then
\[
 d(Y)=\sum_{c_Y(v)\subseteq Z} w(a(v))+
              \sum_j W(b_j)\bigl(\rho(H_j/T)-e_j(Z)\bigr)
\]
is a finite nonnegative integer independent of the choices.
Here $c_Y(v)$ is the center of the place $v$.
\end{lemma}

\begin{proof}
Under a further resolution isomorphic over $U$, both $\rho(H_j/T)$
and $e_j(Z)$ increase by the number of exceptional curves. Indeed
their classes are independent modulo pullbacks by negative
definiteness, and span modulo pullbacks by pushing down divisors.
A common resolution gives independence of $H_j$.

\emph{Finiteness.}
Take a log resolution $V\to Y$ on which the strict transforms of the $S_j$
are disjoint, blowing up their pairwise intersections if necessary.
All exceptional coefficients in the crepant boundary are negative.
By the parameter estimate in the proof of Lemma~\ref{ch:count}, a place
exceptional over this resolution with $a<1$ must be centered on
a curve in a positive component. A point would give $A\ge3-b>2$
and off the positive components $A\ge2$. At the generic point
of such a curve write the boundary in regular parameters $x,y$
with coefficients $b>0$ and $d\le0$, allowing $d=0$. Then
\[
  2>A(v)=A(v,V,\divi(xy))+(1-b)v(x)+(1-d)v(y).
\]
The first term is a nonnegative integer. Hence it vanishes,
$v(y)=1$ and $k=v(x)<1/(1-b)$. Such a place is determined by
$k$. Indeed blowing up the crossing replaces
$(k,1)$ by $(k-1,1)$ for $k>1$, preserving the reduced log
canonical divisor by pullback. For $k=1$ the new center avoids
both strict transforms since $v(x/y)=0$. Being a stratum, it is
the exceptional divisor itself. Conversely the $k$th blowup gives
discrepancy $k(1-b)-d$.

Only finitely many curves on each transformed surface map into
$Z$, as its inverse image there is a proper closed subset. This
proves finiteness, the exceptional primes on $V$ contributing a
finite sum as well. On enlarging $Z$, the same calculation on $U$
gives no weight at a new point or a new curve off the boundary.
For a new curve in $S_j$ it gives exactly $W(b_j)$ since $d=0$,
while $e_j(Z)$ increases by one. Taking unions gives independence
of $Z$.

\emph{Nonnegativity.}
The curves contracted by
$H_j\to S_j^\nu$ account for at most $\rho(H_j/T)$ by negative
definiteness. Over a curve $C$ in $Z$, work on the regular local
surface at its generic point \cite[Corollary~2.30(1)]{Kol}.
Write $m_j=\mult_C S_j$. Each curve on $H_j$ dominating $C$ is
the strict transform of a branch on $S_j^\nu$. There are at most
$m_j$ such branches. Indeed a general parameter cuts the curve germ
in length $m_j$, the sum of its orders on the normalization
weighted by the residue degrees. The equality follows by applying
multiplication by the parameter to the normalization sequence,
since on the finite length quotient the kernel and cokernel have
equal length.

The first blowup has discrepancy $1-\sum m_jb_j>0$, hence
weight at least $\sum m_jw(1-b_j)$. Further terms in $W(b_j)$
occur only for $b_j>1/2$. At most one such component contains
$C$, and then $m_j=1$. For this regular branch alone the successive
blowups above give discrepancies $k(1-b_j)$. Restoring the other
effective components can only decrease them. Thus the weights over
$C$ account for all subtractions over $C$.
\end{proof}

\begin{lemma}\label{c:weight}
Fix $0<\alpha<1$. In a sequence as in Lemma~\ref{pre:fixed} there
are only finitely many steps at which the discrepancy of some
exceptional place increases strictly from or to $\alpha$.
\end{lemma}
\begin{proof}
Write $a_i(v)=A(v,X_i,B_i)-1$.
By Lemmas~\ref{ch:count}
and~\ref{pre:comparison}, the finite sets of exceptional places
with $a_i\le0$ decrease and eventually agree. Extract precisely
these places on each remaining $X_i$ by Lemma~\ref{c:extract}.
The resulting terminalizations $Y_i$ are isomorphic in codimension
one. The coefficients of the crepant boundaries are nonincreasing,
so we may assume their positive components correspond.

The nonincreasing integers $W(b_j)$ eventually stabilize.
On two consecutive terminalizations choose a common open set $U$
as in Lemma~\ref{c:difficulty} and common resolutions $H_j$
isomorphic over $U$. The surface terms agree, since the curves
on $H_j$ outside $U$ are the same on both sides. A place has
center in the complement of $U$ on one model precisely when it
does on the other. Thus on this tail
\[
 d(Y_i)-d(Y_{i+1})=
 \sum_{c_{Y_i}(v)\subseteq Y_i\setminus U}
          \bigl(w(a_i(v))-w(a_{i+1}(v))\bigr)\ge0
\]
by crepancy and Lemma~\ref{pre:comparison}. A place with a strict
increase from or to $\alpha$ is exceptional over both terminalizations,
since their prime divisors correspond and have discrepancy at most
zero. Shrink $U$ to omit its centers. By Lemma~\ref{c:difficulty}
the left side is unchanged and this place contributes at least
one on the right. This proves the lemma.
\end{proof}

\begin{proposition}\label{c:termination}
In a sequence of flips of a $\Q$-factorial dlt threefold pair
$(X,B)$ over $T$, only finitely many flipping or flipped loci
contain a curve in the support of the boundary on the corresponding
side. If $K_X+B\equiv_T M\ge0$, every $(K_X+B)$-MMP over $T$
terminates.
\end{proposition}
\begin{proof}
Assume first that $(X,B)$ is klt. On either side of a flip let
$C$ be a contracted curve contained in the boundary. At a singular
generic point use an exceptional curve of the minimal resolution
as in Lemma~\ref{pre:fixed}. At a regular generic point the first
blowup gives $a=1-\sum m_jb_j\in(-1,1)$. The positive coefficients
on the $X_i$ are fixed and $\sum m_jb_j<2$ by klt. Thus in either
case we have a strict increase from or to one of finitely many
values, by Lemma~\ref{pre:comparison}.
For positive values apply Lemma~\ref{c:weight}. For nonpositive
values use the finite set of exceptional places with $a_1\le0$.
For each such place at most one strict increase starts and at
most one ends at a given value.

In the dlt case Theorem~\ref{ch:special} eventually makes
both loci disjoint from $F=\lfloor B\rfloor$. The same flips are
then flips for the klt pair $(X,B-F)$, proving the first assertion.

For the second assertion discard also the finitely many divisorial
steps. Numerical equivalence to $M$ persists by the observation preceding
Lemma~\ref{c:floorprogram}. Choose $\epsilon>0$ making
$(X,B-F+\epsilon M)$ klt at the beginning of this tail. Since
\[
 K+B-F+\epsilon M\equiv_T(1+\epsilon)(K+B)-F ,
\]
the same flips are flips for this pair. Yet every flipping curve
has negative degree against $M$, hence lies in its support, a contradiction.
For the effective case in characteristic $p>5$ compare
\cite[Theorem~1.6]{WaldronLC}.
\end{proof}

\subsection{The program for a big adjoint}

\begin{lemma}\label{c:bigstep}
Let $(X,B)$ be a projective $\Q$-factorial klt threefold with
rational boundary and $D=K_X+B$ big. Every $D$-negative extremal
ray $R$ admits a semiample rational support $L$ with $L-D$ ample.
Its contraction is birational onto a normal projective variety
and satisfies \eqref{c:descent} for every $\Q$-Cartier divisor
trivial on $R$. The divisorial contraction or flip gives a
projective $\Q$-factorial klt pair.
\end{lemma}
\begin{proof}
Choose $A$ rational ample with $(D+A)\cdot R<0$. By the
pseudo-effective cone theorem \cite[Lemma~2.2]{GNT} only finitely
many extremal rays are negative for $D+A$, all generated by curves.
Thus $R$ is rational and isolated. Since $D\sim_\Q M\ge0$, some
component of $M$ is negative on $R$. Apply
Lemma~\ref{c:birational} and, in the small case,
Proposition~\ref{c:flip}. Discrepancy comparison gives klt.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{c:program}]
The adjoint stays big since sections push forward injectively.
Thus Lemma~\ref{c:bigstep} gives the steps and
Proposition~\ref{c:termination} gives termination. By
Lemma~\ref{pre:comparison} discrepancies increase strictly for
all contracted primes. Hence the last model is a log minimal
model, and it is good by Proposition~\ref{c:bigbpf}.
\end{proof}

\section{Lengths of extremal rays}\label{d:lengths}

Let $X$ be a projective $\Q$-factorial klt threefold. To bound
the length of an extremal ray we use adjunction in the birational
case and bend and break in the fiber type case. For use in
Section~\ref{g:section} we specify where we can find the curve.

\begin{lemma}\label{d:length}
Let $f\colon X\to Z$ be a birational contraction of one extremal
ray, with $Z$ projective. Suppose $Z$ is $\Q$-factorial in the
divisorial case and a $\Q$-factorial flip exists in the small case.
Let $(X,\Phi)$ be klt and $F=K_X+\Phi$ negative on the ray.
Over any open set meeting $f(\Exc f)$ there is a contracted
rational curve $C$ with $0<-F\cdot C<3$.
\end{lemma}
\begin{proof}
We adapt \cite[Lemma~3.2]{BW}. Let $X'$ be $Z$ or the flip and $U$
the normalization of the graph of $X\dashrightarrow X'$. Take
a log resolution $W$ of $(X,\Phi)$ dominating $U$ and resolving
also $\Exc f$. Write $\alpha,\beta$ for the maps to $X,X'$.
In the transform of $\Phi$ give coefficient one to every
$\beta$-exceptional prime. For the resulting boundary $B$ we have
\[
                      K_W+B=\alpha^*F+E,
\]
where $E$ is effective with support precisely the $\beta$-exceptional
primes. Indeed these are the $\alpha$-exceptional primes and the
transforms of divisors contracted by $f$. Their coefficients in $E$
are their log discrepancies for $(X,\Phi)$.

Run the $(K_W+B)$-MMP over $U$. The equality persists, so every
negative ray is negative on a component of $E$, hence of
$\lfloor B\rfloor$. By Lemma~\ref{c:floorprogram} we reach a model,
still denoted by $W$, with $E$ nef over $U$.

Restrict to the given open set of $Z$. We still have $E\ne0$.
Otherwise $\beta$ is small, hence an isomorphism by
$\Q$-factoriality of $X'$. In the divisorial case this is impossible
since $\beta=f\alpha$. In the flipping case $\alpha$ would likewise
be small, hence an isomorphism, contrary to the change of sign
under the flip.

By negativity there is an $E$-negative extremal ray over $X'$.
Since $\alpha^*F$ is nonpositive over $X'$, Lemma~\ref{c:floor}
gives a rational generator $\gamma$ of $(K_W+B)$-length at most
three. If $\alpha$ contracts $\gamma$, then so does $W\to U$ by
finiteness of the normalization, contrary to $E\cdot\gamma<0$.
Thus
\[
          0<-F\cdot\alpha_*\gamma<-(K_W+B)\cdot\gamma\le3 .
\]
The reduced image is rational by L\"uroth's theorem.
\end{proof}

\begin{lemma}\label{d:fiber}
Let $D=K_X+B$ with $B\ge0$, and $A$ an ample real divisor.
Suppose $L=D+A$ is nef and $L^3=0$. Through every smooth closed
point $x$ there is a rational curve $R$ with
\[
                  L\cdot R=0,\qquad 0<-D\cdot R\le4 .
\]
In particular, for a contraction of fiber type of a $D$-negative
extremal ray there is a contracted rational curve of length at most
four above any nonempty open set of the projective target.
\end{lemma}
\begin{proof}
Since $L^3=0$, expansion gives
$L\cdot(L+tA)^2\le 2tA\cdot(L+tA)^2$ for $t>0$,
cf.\ \cite[Lemma~5.1]{CTX}. For each integer $m\ge2$ take
$0<2t<m^{-2}$. By rational approximation and rescaling choose a very
ample divisor $P$ with $\rho=(L\cdot P^2)/(A\cdot P^2)<m^{-2}$.
Intersect two general members of $|aP|$ through
$x$ for $a\gg0$. After blowing up $x$ and subtracting the
exceptional divisor once, the system is very ample. Thus the
intersection $C$ is integral by Bertini and independence of the
two local equations to first order at $x$. The first member
meets the singular locus in finitely many points and the second
misses them.

Since $B\cdot P^2\ge0$, we have $-K_X\cdot C\ge(1-\rho)A\cdot C>0$.
Applying \cite[Theorem~1.1]{JLR} to $C$ and $A+mL$ gives a
rational curve $R_m$ through $x$ with
\[
     (A+mL)\cdot R_m\le4\,\frac{(A+mL)\cdot C}{-K_X\cdot C}
                     \le4\,\frac{1+m\rho}{1-\rho}.
\]
The right side tends to four. The bound on $A$-degrees bounds the
degrees for any fixed ample Cartier divisor. Hence one numerical
class occurs infinitely often. It has $L$-degree
zero and $A$-degree at most four. For the last assertion take
$L$ to be the pullback of a sufficiently large multiple of an
ample divisor on the target, so that $L-D$ is ample.
\end{proof}

\begin{lemma}\label{d:separation}
Let $X$ be projective over $T$ and $D$ a real Cartier divisor.
Suppose that whenever $A$ is ample over $T$ and $D+A$ is nef
but not ample over $T$, there is a vertical rational curve $C$
with $(D+A)\cdot C=0$ and $-D\cdot C\le4$. Then for every $H$
ample over $T$ there are finitely many vertical rational curves
$C_i$ with
\begin{equation}\label{d:finite}
      \NE(X/T)=\NE(X/T)_{D+H\ge0}+\sum_i\R_{\ge0}[C_i],
      \qquad H\cdot C_i<-D\cdot C_i\le4 .
\end{equation}
\end{lemma}
\begin{proof}
Take one vertical rational curve of each class satisfying the
inequalities in \eqref{d:finite}. There are finitely many by the
bound on $H$-degrees. The cone on the right is closed by compactness
of its slice $H=1$. If it is a proper subcone, separate it from
a point of $\NE(X/T)$ by a divisor $J$ nonnegative on the subcone
and negative at the point. The first nef class $N$ on the segment
from $J$ to $H$ is positive on the nonzero classes of the subcone.
Thus $D+H<0$ on the nonempty slice $N=0$, $H=1$. By compactness
$mN-D$ is ample over $T$ for $m\gg0$. Applying the hypothesis to
$mN$ gives a curve in the zero face satisfying the inequalities
in \eqref{d:finite}, a contradiction.
\end{proof}

\begin{theorem}[Cone theorem]\label{d:cone}
Let $X$ be a projective $\Q$-factorial klt threefold, $(X,B)$ lc
and $D=K_X+B$. Then \eqref{d:finite} holds over any projective
base $T$ for every relatively ample real divisor $H$. The
$D$-negative extremal rays are locally finite in $D<0$ and each
is generated by a rational curve of length at most four.
\end{theorem}
\begin{proof}
First let $T$ be a point and $L=D+A$ nef but not ample, with
$A$ ample. If $L^3=0$ use Lemma~\ref{d:fiber}. Otherwise take
a big rational klt adjoint $D_0$ with $L-D_0$ ample. Indeed
$D+(1-\epsilon)A$ is big for small $\epsilon>0$. Approximate
$B$ from below by a rational klt boundary and $(1-\epsilon)A$
by a rational ample divisor, and apply Lemma~\ref{pre:perturb}.

An extremal ray of $\NE(X)\cap L^\perp$ is $D_0$-negative,
so Lemma~\ref{c:bigstep} gives a birational step on it. Apply
Lemma~\ref{d:length} to $K_X+(1-\delta)B$ for $0<\delta\ll1$.
A rational curve of least degree on the ray for a fixed ample
Cartier divisor works for all such $\delta$. Letting $\delta$
tend to zero gives length at most three for $D$. This proves
the hypothesis of Lemma~\ref{d:separation}.

For $f\colon X\to T$ take an ample divisor $J$ on $T$ and apply
the absolute result to $H+mf^*J$ for $m\gg0$. Intersect with
the face $\NE(X/T)$ of Lemma~\ref{pre:face}. Varying $H$ gives
the assertions about extremal rays.
\end{proof}

\begin{proposition}\label{d:poly}
Let $X$ be a $\Q$-factorial klt threefold projective over $T$
and $\mathcal P$ a rational polytope of lc boundaries. Suppose
the cone theorem holds over $T$ for the vertices. The set of
$B\in\mathcal P$ with $K_X+B$ nef over $T$ is cut out by finitely
many extremal ray inequalities. In particular it is a rational polytope.
\end{proposition}
\begin{proof}
Let $B_1,\ldots,B_s$ be the vertices and $r$ a common Cartier
index for their adjoints. On each extremal ray negative for some vertex
choose a rational curve $C$ of least degree for a fixed relatively
ample Cartier divisor. The length bound holds for every vertex
negative on the ray. Thus the vectors
$\big(r(K_X+B_j)\cdot C\big)_{1\le j\le s}$ are integral and
bounded below coordinatewise. Only finitely many are minimal in
the product order, since every infinite sequence has a subsequence
nondecreasing in each coordinate. By convexity it suffices to
test the minimal vectors, cf.\ \cite[Proposition~3.8(3)]{BW}.
\end{proof}

\section{Base point freeness}\label{d:base}

For the moment the ground field is uncountable. Let $(X,B)$ be a
projective $\Q$-factorial klt threefold pair with $B$ rational and
big and $D=K_X+B$ nef. By nef reduction \cite{BCE},
\cite[Theorem~2.9]{CTX} there is a proper morphism $U\to V$ from
a dense open subset of $X$ such that $D$ is numerically trivial
on a very general fiber and every $D$-trivial curve through a
very general point lies in its fiber. We take the Stein
factorization and put $n(D)=\dim V$.

\begin{lemma}\label{d:reduction}
If $n(D)=1$ or $2$, there is a diagram
\[
                    X\xleftarrow{\pi}W\xrightarrow{g}Z
\]
with $\pi$ projective birational, $g$ a contraction onto a smooth
projective model of
$V$, and $\pi^*D\sim_\Q g^*P$ for a nef rational divisor $P$.
If $n(D)=2$, we may take $\pi$ to be an isomorphism along the
general fibers.
\end{lemma}
\begin{proof}
Shrink $V$ to a smooth open set. The generic fiber $F$ over
$K=k(V)$ is normal and projective with $H^0(F,\OO_F)=K$.
Spreading out each curve on $F$ in a flat family and specializing
its degree at a very general point gives $D|_F\equiv0$.
We have $D|_F\sim_\Q K_F+B_F$ by transitivity of dualizing
complexes, as the factor from the base is a one-dimensional
$K$-space. A log resolution localizes to a regular resolution
with the same crossing parameters and crepant coefficients on the
remaining divisors. Thus $(F,B_F)$ is klt over $K$.

For a surface $F$, abundance over $K$ \cite[Theorem~1.1]{TI}
gives $D|_F\sim_\Q0$. For a curve $F$, a Kodaira decomposition of
$B$ gives $\deg B_F>0$. Thus $\deg\omega_F<0$ and
$H^1(F,\OO_F)=0$ by duality. Riemann--Roch gives a section of
every line bundle of degree zero, necessarily without zeros.
Again $D|_F\sim_\Q0$.

Normalize the closure of the graph in the product of $X$ and a
normal projective completion of $V$. By properness this leaves
the family over $V$ unchanged, and the Stein factor is trivial
by normality. Apply \cite[Lemma~2.10]{Xu} to the pullback of
$D$ on this graph, cf.\ \cite[Proposition~2.1]{Kaw85} and
\cite[Lemma~3.2]{WaldronFG}. Resolving the new base and normalizing
the main component gives the stated diagram. The Stein factor
is again trivial and lifting curves gives nefness of $P$. The proper birational morphism from $W$ to
the normalized graph is an isomorphism in codimension one on
the graph. Thus its exceptional image has dimension at most
one and, if $\dim V=2$, the general fibers are unchanged.
\end{proof}

Suppose $n(D)=2$. For a counterexample of least Picard number
we shall make $D-\epsilon H$ nef by finitely many $D$-trivial
flips, where $H$ comes from the base and $0<\epsilon\ll1$.
A surface section will then give both bigness and semiampleness
on the base. Compare \cite[proof of Lemma~4.2]{WaldronFG} and
\cite[proofs of Propositions~5.7 and~5.10]{Xu}.

\begin{proposition}\label{d:semi}
Let $(X,B)$ be a projective $\Q$-factorial klt threefold pair
over an uncountable algebraically closed field. If $B$ is rational
and big and $D=K_X+B$ is nef, then $D$ is semiample.
\end{proposition}
\begin{proof}
Take a counterexample of least Picard number. This excludes
$D$-trivial divisorial steps to $\Q$-factorial models. Indeed $D$
pulls back by Lemma~\ref{pre:comparison}, so klt and nefness
persist. The boundary stays big by pushforward of sections.
Semiampleness of the new adjoint would imply that of its pullback.

By Proposition~\ref{c:bigbpf}, $D$ is not big. Write
$B\sim_\Q A_0+E_0$ with $A_0$ ample and $E_0\ge0$. For small
rational $v>0$ the pair with boundary $\Delta=(1-v)B+vE_0$
is klt and $D\sim_\Q K_X+\Delta+vA_0$. Hence $n(D)\le2$
by Lemma~\ref{d:fiber}. For $p>2$ and $n(D)=2$ the canonical
bundle formula already gives $\kappa(D)=2$ by
\cite[Lemma~4.15]{Witaszek} applied to $D$ and $(X,\Delta)$.

If $n(D)=0$, then $D\equiv0$ and $-(K_X+\Delta)$ is ample.
By Theorem~\ref{d:cone} rational curves span $\NE(X)$. Thus
every morphism to an abelian variety is constant, since the
pullback of an ample divisor is numerically trivial. By Albanese
duality $\Pic^0(X)_{\red}=0$, so $D\sim_\Q0$
\cite[Remark~9.5.25 and Theorem~9.6.3]{Kleiman}.
If $n(D)=1$, the divisor $P$ of Lemma~\ref{d:reduction} has
positive degree since otherwise $D\equiv0$. Thus $P$ is ample,
which suffices.

Assume $n(D)=2$. For a general very ample section $H_Z$ on $Z$
put $H=\pi_*g^*H_Z$. We may assume $B\ge bH$ for some rational
$b>0$. Indeed write $B\sim_\Q E+dH$ with $E\ge0$ and $d>0$
rational, and replace $B$ by $(1-s)B+s(E+dH)$ with $s>0$
small and rational. Take $b=sd$ and still write $D=K_X+B$.

\smallskip\noindent
\emph{Claim.} Fix positive integers $r,c$ with $rD$ Cartier and $c>4r+1$.
A finite sequence of $D$-trivial flips makes $M=D-\epsilon H$
nef, where $\epsilon=b/c$.

\smallskip
Put $F=D-bH$, so $cM=(c-1)D+F$. On each model we keep the
pairs for $D,F,M$ klt and $D$ nef with all curve degrees in
$\frac1r\Z$. If $M$ is not nef, choose $A$ ample with $L=M+A$
nef but not ample by varying the coefficient of an ample divisor.

Suppose first that $L$ is big. Take an extremal ray in $L^\perp$.
It is negative for $M$ and hence for $F$. By Theorem~\ref{d:cone}
it is isolated and has a rational generator $\Gamma$ with
\[
                0\le(c-1)D\cdot\Gamma<-F\cdot\Gamma\le4.
\]
Thus $D\cdot\Gamma=0$. A Kodaira decomposition of $L$ gives a prime
negative on the ray. By Lemma~\ref{c:birational} applied to $M$
the ray has a birational contraction, necessarily small by
minimality. The flip of Proposition~\ref{c:flip} is also a flip
for $F$ by numerical proportionality and is crepant for $D$.
The stated conditions persist by Lemma~\ref{pre:comparison}.
Indeed the flipped curves have $D$-degree zero and every other
curve has the degree of its strict transform on the preceding
model by projection from the
normalized graph.

If $L$ is not big, apply Lemma~\ref{d:fiber} on the current model
to $cL=F+((c-1)D+cA)$. Through a very general point there is a
rational curve $R$ with $L\cdot R=0$ and
$((c-1)D+cA)\cdot R\le4$. Again $D\cdot R=0$, so its transform
on $X$ lies in a very general fiber of the nef reduction.
The entire fiber misses $H$ and lies in the common open set of
the small maps. Indeed the complement of that open set in $X$
has dimension at most one, so its intersection with $U$ cannot
dominate $V$, and we can avoid $H_Z$. Hence $H\cdot R=0$ and
$0=L\cdot R=A\cdot R>0$, a contradiction.

Finally on every flipped curve $C^+$ we have
$0<M^+\cdot C^+=-\epsilon H^+\cdot C^+$. Thus $C^+$ lies in the
support of $B^+-\epsilon H^+\ge(b-\epsilon)H^+$. Applying
Proposition~\ref{c:termination} to the flips for $M$ proves the claim.

\smallskip\noindent
\emph{The surface section.}
Let $Y$ be the last model. Take a common resolution $W'$ of $X$ and
$Y$ dominating $W$ and write $p\colon W'\to Y$, $f\colon W'\to Z$
for the induced maps. By crepancy $p^*D_Y\sim_\Q f^*P$, and
by smallness $p_*f^*H_Z=H_Y$.
Consequently $G=p^*H_Y-f^*H_Z$ is $p$-exceptional and effective
by negativity, since $-G$ is nef over $Y$.

Take a general very ample surface $S$ on $Y$. It contains no
center of a $p$-exceptional divisor, so $p^*S$ is its strict
transform. Resolve this transform and write $\tau\colon S'\to Y$
and $\sigma\colon S'\to Z$ for the induced maps. The divisor
$p^*S$ has positive degree on the generic fiber of $f$ since
$p$ is birational. Thus $\sigma$ is generically finite and
surjective. The restriction $G'$ of $G$ to $S'$ maps to finitely
many points of $S$ since $\dim p(\Supp G)\le1$. Now
\[
       \sigma^*P\sim_\Q\tau^*D_Y
          \sim_\Q\tau^*M_Y+\epsilon\sigma^*H_Z+\epsilon G'.
\]
Since $\tau^*M_Y$ is nef and $\sigma^*H_Z$ is nef and big,
$\sigma^*P$ is big as well as nef. Its exceptional locus is a
finite union of curves by Kodaira's lemma. Each such curve
not contained in $\Supp G'$ has zero intersection with all three
terms, hence is contracted by $\sigma$ and misses $G'$. Thus each reduced
connected component maps to a point by $\sigma$ or by $\tau$.
In either case $\sigma^*P$ is $\Q$-linearly trivial on the whole
component. By \cite[Theorem~1.9 and Lemma~2.10]{Keel},
$\sigma^*P$ is semiample and so is $P$ since $Z$ is normal.
This gives semiampleness of $D$, a contradiction.
\end{proof}

\begin{theorem}[Base point free theorem]\label{d:bpf}
Let $(X,\Delta)$ be a $\Q$-factorial klt threefold pair over an
algebraically closed field and
$f\colon X\to T$ a projective morphism to a projective variety.
If $L$ is $\Q$-Cartier and nef over $T$ and $L-(K_X+\Delta)$
is nef and big over $T$, then $L$ is semiample over $T$.
\end{theorem}
\begin{proof}
Compare \cite[proof of Theorem~1.2]{BW}.
Adding a small multiple of the effective part of a relative
Kodaira decomposition to $\Delta$ makes the difference ample
over $T$. We may now approximate $\Delta$ by a rational klt
boundary. For $H$ very ample on $T$ take $e>0$ so large that
$L+ef^*H-(K_X+\Delta)$ is ample. Then $L+mf^*H$ is nef for
every integer $m>e+4$. Indeed it is nonnegative on vertical
curves and on $\NE(X)_{K_X+\Delta\ge0}$. On each remaining
extremal ray the short generator of Theorem~\ref{d:cone} has
$f^*H$-degree at least one. By Lemma~\ref{pre:perturb} write
$L+mf^*H\sim_\Q K_X+B$ with $B$ a big rational klt boundary.

To apply Proposition~\ref{d:semi} if the field is countable,
extend it to an uncountable algebraically closed field.
The pair stays klt by base change of a log resolution and nefness
persists by ample approximation. Apply Lemma~\ref{c:extract}
to the empty set to obtain a small projective $\Q$-factorialization.
The crepant boundary is the pullback of $B$, hence big.
Semiampleness descends by the projection formula and then by
faithful flatness and base change for global sections. Removing
the pullback twist gives the assertion.
\end{proof}

\begin{proposition}\label{d:steps}
Let $X$ be a projective $\Q$-factorial klt threefold over a
projective base $T$ and $(X,B)$ lc. Every $(K_X+B)$-negative
extremal ray over $T$ has a projective contraction of relative
Picard number one. Every $\Q$-Cartier divisor trivial on the ray
descends up to rational linear equivalence. Small contractions
admit flips. After a birational step the variety is again
$\Q$-factorial klt and the pair remains lc, and dlt or klt
if so initially.
\end{proposition}
\begin{proof}
The ray is absolute extremal by Lemma~\ref{pre:face}. Take a
rational klt boundary $\Delta$ close to $B$ preserving negativity.
By Theorem~\ref{d:cone} and Lemma~\ref{c:isolate} there is a
rational nef support $L$ with $L-(K_X+\Delta)$ ample. By
Theorem~\ref{d:bpf} it defines a contraction $g\colon X\to Z$
over $T$. For $M$ $\Q$-Cartier and trivial on the ray,
$M-(K_X+\Delta)$ is ample over $Z$. Applying the same theorem
over $Z$ gives \eqref{c:descent} by factorization. In the divisorial case an
exceptional prime is negative on the ray by negativity, so the
target is $\Q$-factorial as in Lemma~\ref{c:birational}. In the small
case apply Proposition~\ref{c:flip}. Compare discrepancies for
$B$ and for $\Delta$ to obtain the last assertion.
\end{proof}

\section{Special termination and log canonical thresholds}\label{e:generalized}

The direct image of a nef divisor need not be nef. To vary its
coefficient in Section~\ref{f:section}, we retain the divisor on
the higher model as in \cite[Definition~1.4 and \S4]{BirkarZhang}.

Let $X$ be normal of dimension at most three, projective over $T$.
A \emph{nef part} $\mathbf N=\sum_j\mu_j\overline{N_j}$ is a
fixed finite sum, possibly empty, with $\mu_j>0$ and $N_j$
Cartier and nef over $T$ on a common projective birational model.
The bar denotes the Cartier b-divisor given by pullback to higher
models. Its trace $N_{j,V}$ on any model $V$ is the direct image
from a common higher model. Put $\mathbf N_V=\sum_j\mu_jN_{j,V}$.

For a generalized pair $(X,B,\mathbf N)$ we require $B\geq0$
and $L=K_X+B+\mathbf N_X$ real Cartier. On a log resolution
$f\colon W\to X$ carrying the nef part write
\[
 K_W+B_W+\mathbf N_W=f^*L,\qquad
 A(E,X,B,\mathbf N)=1-\mult_E B_W\quad(E\subset W).
\]
On higher models the log discrepancies are those of $(W,B_W)$.
The pair is generalized lc or generalized klt according as they
are nonnegative or positive. In the lc case a prime of log
discrepancy zero is an lc place and its image an lc center.
By the parameter inequality in Lemma~\ref{ch:count} and by
blowing up strata, the centers are precisely the images of the
strata of the coefficient-one part of $B_W$.

We call a generalized lc pair \emph{generalized dlt} if on an
open set containing all generic points of lc centers, $(X,B)$
has simple normal crossings and each $\overline{N_j}$ descends,
i.e., is the pullback of a Cartier divisor there.
For $X$ $\Q$-factorial, negativity gives
\begin{equation}\label{e:defect}
                R_j=f^*N_{j,X}-N_{j,W}\geq0 .
\end{equation}
Thus $A(E,X,B)\geq A(E,X,B,\mathbf N)$, with equality over the
indicated open set. In the generalized dlt case $(X,B)$ is then
dlt with the same lc centers and $X$ is klt. Deleting
$\lfloor B\rfloor$ makes the generalized pair klt since every lc
center lies in its support.

\subsection{Adjunction}

For the coefficient formula below compare
\cite[Lemmas~3.1--3.2]{YYZ}. We work on the normalization of
the prime divisor and allow the local index to be divisible by $p$.

\begin{lemma}\label{e:adjunction}
Let $X$ be $\Q$-factorial and $(X,S+B,\mathbf N)$ a generalized
dlt threefold or a generalized lc surface, where $S$ is a prime
of coefficient one and $B=\sum b_iD_i$. Write
$\nu\colon U=S^\nu\to X$ for the normalization followed by
inclusion. Adjunction gives a generalized lc pair
\begin{equation}\label{e:restriction}
       K_U+\Theta+\mathbf N^S_U=\nu^*(K_X+S+B+\mathbf N_X).
\end{equation}
In the generalized dlt case $U$ is $\Q$-factorial, the induced
pair is generalized dlt and its lc centers correspond to the
ambient lc centers properly contained in $S$.

At a prime of $U$ either the different of $(X,S)$ alone contributes
one or the coefficient of $\Theta$ is
\begin{equation}\label{e:different}
       \beta=1-\frac1r+\frac{\sum n_i b_i+\sum e_j\mu_j}{r},
       \qquad r\in\Z_{>0},\quad n_i,e_j\in\Z_{\geq0}.
\end{equation}
\end{lemma}

\begin{proof}
Write $S'$ for the strict transform on $W$, $g\colon S'\to U$
and $S'+B_W$ for the crepant boundary. Choose a rational top form
with a simple pole at $S$ and representatives of the $N_j$ of
order zero at $S'$. To restrict a real Cartier divisor of order
zero we may take each Cartier summand of order zero, subtracting
its order times the divisor of a fixed uniformizer. Taking residues gives
\[
 K_{S'}+B_W|_{S'}+\sum\mu_j N_{j,W}|_{S'}
                  =g^*\nu^*(K_X+S+B+\mathbf N_X).
\]
The restricted divisors define $\mathbf N^S$ and
$\Theta=g_*(B_W|_{S'})$. The crepant boundary $B_W|_{S'}$ is a
simple normal crossings subboundary, so all log discrepancies
are nonnegative. By ordinary adjunction and \eqref{e:defect},
\begin{align}
 \Theta&=\Diff_U(0)+\sum b_i\nu^*D_i+\sum\mu_j H_j,
       & H_j&=g_*(R_j|_{S'})\geq0,\label{e:contributions}\\
 \nu^*N_{j,X}&=H_j+g_*(N_{j,W}|_{S'}).&&\label{e:nef-restriction}
\end{align}
In particular $\Theta\geq0$. We compute the multiplicities
$n_i/r,e_j/r$ of $\nu^*D_i,H_j$ separately.

Localize at the image of the prime. On the resulting excellent
surface germ $(V,v)$ the pair $(V,S)$ is lc. At a non-plt point
the different is one on each normalized branch
\cite[Definition~2.34 and Proposition~2.35(5)]{Kol}.
All additional contributions vanish since $\Theta\leq1$.

At a plt point $S$ is regular by \cite[Theorem~2.31]{Kol}.
Take $r=1$ if $V$ is regular. Otherwise the minimal resolution
has a chain $C_1,\ldots,C_l$ of projective lines over the
possibly imperfect field $\kappa(v)$. Consecutive intersections
have degree one. The strict transform $S_0$ meets only $C_1$,
transversally in a rational point. The conic exception of
\cite[Corollary~3.31(1) and \S3.35]{Kol} requires $S=0$.
Put $M=(-C_i\cdot C_j)$ and $r=\det M$. For the vector $a$ of
exceptional log discrepancies, adjunction gives
\[
             (Ma)_j=-(K+S_0+\textstyle\sum C_i)\cdot C_j
                    =\delta_{jl}.
\]
The corner cofactor is one. Hence $a_1=1/r$ and the different
is $1-1/r$ by \cite[(2.34.2) and Claim~3.35.1]{Kol}.
The singularity is rational and $rD$ is Cartier for every integral
Weil divisor $D$ by \cite[Propositions~2.28 and 10.9(3)]{Kol}.
Apply this to $D_i$ and $N_{j,X}$. Then $r\nu^*D_i$ and $rR_j$
are integral over the germ, hence so is $rH_j$. This proves
\eqref{e:different} also when $p$ divides $r$.

In the generalized dlt case $(X,S)$ is plt. Indeed a proper lc
center in $S$ would also be an ambient lc center, whereas $X$
and $S$ are smooth at its generic point. Thus $(U,\Diff_U(0))$
is klt by ordinary adjunction and $U$ is $\Q$-factorial by the
same surface results.
Each lc center on $U$ comes from a coefficient-one stratum on
$S'$, hence maps to an ambient lc center properly contained in
$S$. At its generic point the normal crossings and descent
conditions restrict to $S$. Conversely each ambient stratum
properly contained in $S$ gives a stratum on $U$ there.
\end{proof}

\begin{lemma}\label{e:arithmetic}
If the coefficients and weights belong to a fixed DCC set
$I\subset\R_{\geq0}$, the coefficients in adjunction satisfy DCC.
For fixed $\beta$ only finitely many members of $I$ occur with
positive multiplicity in \eqref{e:different}. The same holds for
expressions of a fixed number as a sum of elements of $I$.
\end{lemma}
\begin{proof}
Adjoin $0,1$ to $I$. Its least positive element bounds the number
of positive terms in a bounded sum. Pad the sums with zeros
and take nondecreasing subsequences term by term. This proves
DCC for sums. If a fixed sum admitted infinitely many distinct
summands, we could take one strictly increasing and all others
nondecreasing, a contradiction. In
\eqref{e:different} the numerator sum is $1-r(1-\beta)\geq0$.
It equals one at $\beta=1$, and $r$ is bounded when $\beta$ is
bounded away from one.
\end{proof}

\subsection{Special termination}

Consider a given $L$-negative divisorial contraction or flip
$X\dashrightarrow X^+$ with $L^+$ real Cartier. On a common
resolution $p,q$ carrying the nef part, its traces cancel.
Lemma~\ref{pre:comparison} gives
\begin{equation}\label{e:comparison}
             B_W-B_W^+=p^*L-q^*L^+\geq0 .
\end{equation}
Thus generalized lc and klt persist. Every new lc center is the
transform of an old one at whose generic point the map is an
isomorphism, by the support assertion of the lemma. This also
preserves generalized dlt.

\begin{theorem}\label{e:special}
In a sequence of flips over $T$ of a $\Q$-factorial generalized
dlt threefold $(X,B,\mathbf N)$, with all models $\Q$-factorial,
the flipping and flipped loci eventually miss the respective
round downs.
\end{theorem}

\begin{proof}
Compare \cite[\S4]{ShokurovLogFlips},
\cite[Proposition~2.16, arXiv version]{FW} and
\cite[Proposition~3.3]{YYZ}. Write $X_i\dashrightarrow X_{i+1}$
for the flips, with $B_i$ transformed and $\mathbf N$ fixed.
After finitely many steps the lc centers persist by
\eqref{e:comparison}. In particular the
flips miss the point centers. Fix a component $S_i$ of
$\lfloor B_i\rfloor$ and put $U_i=S_i^\nu$. On the common
resolved transform $S'$ the crepant boundaries of the adjunctions
satisfy
\begin{equation}\label{e:floor}
        \Theta'_i-\Theta'_{i+1}=P|_{S'}\geq0,\qquad
        P=p^*L_i-q^*L_{i+1}.
\end{equation}

Let $C_i\subset S_i$ be a curve center. Take the strict transform
$C'$ of the corresponding prime of $U_i$ on $S'$, even if the
ambient resolution blows up $C_i$. It has coefficient one on both
sides and is smooth. Its proper birational maps to $C_i^\nu$ and
$C_{i+1}^\nu$ identify these normalizations. Adjunction again
gives the difference of the two boundaries on this fixed curve
\[
    (\Theta'_i-C')|_{C'}-(\Theta'_{i+1}-C')|_{C'}
                         =(P|_{S'})|_{C'}\geq0 .
\]
Indeed we can use the same forms and Cartier representatives
on both sides at each restriction. To prescribe orders on the
surface a multiplier in $k(S_i)^*$ lifts to a unit at the generic
point of $S_i$. The multiplicity of $P|_{S'}$ at $C'$ is zero.
If either center meets the corresponding exceptional locus, the
difference is nonzero by Lemma~\ref{pre:comparison}. The effective
boundaries decrease on the finite support of the first, with
coefficients satisfying DCC by two applications of
Lemma~\ref{e:arithmetic}. Eventually the flips miss all curve
centers.

Renumber so that the maps are isomorphisms near all centers of
dimension at most one. Write $A_i$ for log discrepancies on $U_i$
with its adjunction. If $F$ is a prime on $U_{i+1}$ over a flipped
curve, its transform on $S'$ lies in $\Supp(P|_{S'})$. Hence
\[
                 A_1(F)\leq A_i(F)<A_{i+1}(F)\leq1
\]
by \eqref{e:floor} and effectivity of the new boundary.
Its center on $U_1$ is generically outside the lc centers,
since the intervening maps are isomorphisms near them and the
flipped curve misses their transforms.
On a log resolution of this generalized klt open set carrying the
nef part, the positive part of the crepant boundary gives a klt
pair with no larger log discrepancies.
Thus $A_1(F)<1$ allows only its boundary primes and the finitely
many exceptional places of Lemma~\ref{ch:count}. At successive
occurrences of $F$ the coefficients $1-A_{i+1}(F)$ decrease
strictly. Lemma~\ref{e:arithmetic} excludes infinitely many
occurrences.

Thus eventually $U_{i+1}$ is finite birational over the common
image of $S_i,S_{i+1}$ on the flipping base, hence is its
normalization. We obtain morphisms $U_i\to U_{i+1}$. Each
non-isomorphism lowers $\rho(U_i/T)$ since pullback is injective
and orthogonal to a contracted curve. Eventually neither side
contains an exceptional curve in its round down. A flipping curve
meeting $S_i$ would now have positive $S_i$-degree, forcing
negative $S_{i+1}$-degree on the flipped curves by
Lemma~\ref{pre:comparison}. This would put them in $S_{i+1}$.
The reverse argument excludes intersections on the flipped side.
\end{proof}

\subsection{Contractions and modifications}

Henceforth $T$ is projective. For comparison see
\cite[Lemmas~2.4 and~2.7]{YYZ}.

\begin{lemma}\label{e:steps}
Suppose $(X,B,\mathbf N)$ is generalized lc and $X$ is a
$\Q$-factorial klt surface or threefold. For every ample real
divisor $A$ over $T$ there is a klt pair $(X,\Delta)$ with
$K_X+\Delta\sim_{\R,T}L+A$. We may prescribe $A(E,X,\Delta)<1$
at finitely many given lc places.

If $L$ is not nef over $T$, an $L$-negative extremal ray exists.
Every such ray has a contraction and, in the small case, a flip.
Birational steps give $\Q$-factorial klt varieties and preserve
generalized lc, klt and dlt.
\end{lemma}
\begin{proof}
Choose $f$ displaying the given places. Multiply $B,\mathbf N$
by $1-\delta$ and add $\delta(B+\mathbf N_X)$ to $A$. For
$0<\delta\ll1$ the pair becomes generalized klt by convexity,
$A$ stays ample over $T$ and the prescribed crepant coefficients
$1-\delta A(E,X,0)$ remain positive. Keep the notation.

Take $H$ ample Cartier on $W$ and $G=f^*f_*H-H\geq0$ by negativity.
For $0<\epsilon\ll1$, $B_W+\epsilon G$ has coefficients below one and
\[
       \mathbf N_W+f^*A-\epsilon G
           =\mathbf N_W+\epsilon H+f^*(A-\epsilon f_*H)
\]
is ample over $T$. By Lemma~\ref{pre:perturb} for the positive
part of $B_W+\epsilon G$, choose an effective representative $P$
up to real linear equivalence over $T$ making
$(W,B_W+\epsilon G+P)$ sub-klt. For $\Delta=B+f_*P$ we have
$K_W+B_W+\epsilon G+P=f^*(K_X+\Delta)$ since the difference is
exceptional and numerically trivial over $X$. For each prescribed
place $E$, effectivity of $G$ and $P$ gives
$0<A(E,X,\Delta)\leq\delta A(E,X,0)<1$.

If the original $L$ is not nef, minimize it at an extreme point
of a compact ample slice of $\NE(X/T)$. For any negative extremal
ray choose $A$ small enough to keep $K_X+\Delta$ negative on it.
Apply Proposition~\ref{d:steps} or
\cite[Theorems~6.2 and 6.4]{Tanaka}. Over the contraction $L$
is numerically a positive multiple of $K_X+\Delta$. By
Lemma~\ref{pre:comparison} this persists on the flip. An $L$-flip
is unique since the pullbacks of two ample transforms coincide by
negativity in both directions, hence contract the same curves.
The singularity assertions follow from ordinary comparison for
$(X,\Delta)$ and \eqref{e:comparison}.
\end{proof}

For the following construction in characteristic greater than
five see \cite[Proposition~2.9]{BernasconiFilipazzi}
and \cite[Lemma~3.4]{YYZ}. Compare \cite[Theorem~9]{KollarRel}.

\begin{proposition}\label{e:mod}
Every generalized lc surface or threefold has a projective
crepant $\Q$-factorial generalized dlt modification extracting
only lc places and displaying any prescribed finitely many of
them. Over a klt surface a prime $E$ exceptional over $X$ with
$A(E,X,0)<1$ can be extracted alone.
\end{proposition}
\begin{proof}
On a log resolution displaying the given places and carrying
the nef part write
\[
 K_W+f_*^{-1}B+\Exc(f)_{\red}+\mathbf N_W
       = f^*L+\sum_{E\ \mathrm{exceptional}} A(E,X,B,\mathbf N)E .
\]
Run the program of Lemma~\ref{e:steps} for the left side over $X$.
The equality persists by pushforward. All negative curves lie in
the exceptional sum, hence in the round down. Every prime omitted
from the sum survives, since a contracted prime is covered by
negative curves. The program terminates by Picard number and
Theorem~\ref{e:special}. Negativity makes the remaining sum zero.

For $(X,0)$ give the chosen $E$ coefficient $1-A(E,X,0)$ on
the left. This omits precisely $E$ from the exceptional sum.
The resulting extraction has relative Picard number one since
every divisor differs from the pullback of its pushforward by
a multiple of $E$.
\end{proof}

\subsection{The ascending chain condition}

For ordinary thresholds see \cite[Theorem~1.1]{HMX} in characteristic zero
and \cite[Theorem~1.10]{Birkar} for threefolds in characteristic
greater than five. We follow the induction of
\cite[Theorems~1.5--1.6 and Proposition~6.1]{BirkarZhang},
cf.\ \cite[Proposition~4.6]{YYZ}. The preprint
\cite[Theorems~1.1, 6.4 and~7.2]{ACCLead} treats ordinary threefold
thresholds and the generalized surface results.

\begin{lemma}\label{e:curve}
Let $(U,\Theta,\mathbf M)$ be a generalized pair with coefficients
and weights in a fixed DCC set. Take $F=U$ for a projective curve,
or $F$ a general fiber of a contraction of a projective
$\Q$-factorial surface $U$ to a curve. If the nef summands have
nonnegative degree on $F$ and $(K_U+\Theta+\mathbf M_U)\cdot F=0$,
the coefficients and weights of terms of positive degree on $F$
belong to a fixed finite set.
\end{lemma}
\begin{proof}
Writing $\Theta=\sum d_iD_i$ and
$\mathbf M=\sum\mu_j\overline{M_j}$, we have
\begin{equation}\label{e:curve-sum}
  2-2h^1(F,\OO_F)=\sum d_i(D_i\cdot F)+\sum\mu_j(M_{j,U}\cdot F).
\end{equation}
Indeed the general scheme fiber misses the singularities and the
exceptional images of a fixed resolution carrying $\mathbf M$.
It has square zero and $h^0(F,\OO_F)=1$ by generic base change.
Thus adjunction gives the formula even for a nonreduced fiber.
The multiplicities on the right are nonnegative integers. A
positive sum equals two, so Lemma~\ref{e:arithmetic} applies.
\end{proof}

In Lemma~\ref{e:adjunction} take such an $F$ on $U$, or an ample
Cartier divisor if $U$ is a surface. Suppose the coefficients and
weights before adjunction satisfy DCC. Finiteness for the terms
of positive degree after adjunction implies finiteness for all
$b_i,\mu_j$ with $\nu^*D_i\cdot F>0$, $\nu^*N_{j,X}\cdot F>0$,
respectively. Indeed by \eqref{e:contributions} and
\eqref{e:nef-restriction}, either a restricted nef summand has
positive degree or the number occurs in \eqref{e:different} at
a prime of positive degree. Apply Lemma~\ref{e:arithmetic},
counting terms on the same prime separately.

The curve calculation gives ACC for surface thresholds. We use
this to prove global ACC for surfaces and then deduce ACC for
threefold thresholds.

\begin{theorem}\label{e:threshold}
Let $(X,B,\mathbf N)$ range over generalized lc surfaces or
threefolds. Let $M\geq0$ be a real divisor and
$\mathbf P=\sum u_j\overline{P_j}$ a nef part over $T$, with
$Q=M+\mathbf P_X$ real Cartier. If the coefficients of $B,M$
and the weights of $\mathbf N,\mathbf P$ belong to fixed DCC
sets, the finite numbers
\[
       \sup\{t\geq0\mid (X,B+tM,\mathbf N+t\mathbf P)
                       \text{ is generalized lc}\}
\]
satisfy ACC.
\end{theorem}
\begin{proof}
Suppose positive finite thresholds $t_i$ increase strictly.
On a log resolution of $(X,B+M)$ carrying both nef parts the
crepant boundary is affine with slope $f^*Q-\mathbf P_W\geq0$
by negativity, since its direct image is $M$. Thus a prime of positive slope
on this resolution computes the threshold. If the prime lies on
$X$, then
$b_i+t_i m_i=1$, $m_i>0$, impossible infinitely often by taking
nondecreasing subsequences of $b_i,m_i$.

Omit indices. Take a modification $h\colon Y\to X$ at $t$ by
Proposition~\ref{e:mod} displaying an exceptional computing
place. Put $Q_Y=h_*^{-1}M+\mathbf P_Y$. Every exceptional prime
has crepant coefficient one at $t$, so
\begin{equation}\label{e:test}
 J=h^*Q-Q_Y=\frac1t\sum_{E\ \mathrm{exceptional}} A(E,X,B,\mathbf N)E
                 \geq0 .
\end{equation}
The computing place has positive slope, hence $J\ne0$.

We choose a component $S$ of $J$ on which $Q_Y$ is big over $X$.
Take ample Cartier divisors $A$ on $Y$ and $D$ on $X$. For
$m\gg0$ choose $H\in|h^*(mD)-A|$ since $h_*\OO_Y(-A)$ has rank
one. Every contracted curve has negative $H$-degree, so $H$
contains every component of $J$. Take $c>0$ least with $cH\geq J$
and a component $S$ of $J$ where equality holds.
Choose the $P_j$ of order zero along $S$. On $\nu\colon U=S^\nu\to S$
we have
\begin{equation}\label{e:slice}
       \nu^*Q_Y\equiv_X c\nu^*A+\nu^*(cH-J).
\end{equation}
The last term is effective since $cH-J$ omits $S$. Take $F=U$
for a curve. On a surface take a general fiber in the Stein
factorization if $h(S)$ is a curve and an ample Cartier divisor
otherwise. In all cases $\nu^*Q_Y\cdot F>0$ by \eqref{e:slice}.

By crepancy the adjoint on $U$ at $t$ is numerically trivial
over $X$. The numbers $1,b,\mu,t_i m,t_i u$ satisfy DCC since
products of nonnegative DCC sets do. Keep $b,t_i m$ separate
even on the same prime. Lemma~\ref{e:arithmetic} gives DCC after
adjunction. For the terms of positive degree on $F$ we have
finiteness by Lemma~\ref{e:curve} or, for a surface over a point,
by Proposition~\ref{e:surface} below. In the latter case the
restricted summands are nef over the ground field and a trace of
positive degree comes from a numerically nontrivial summand.

Some term of $Q_Y$ restricts with positive degree. Thus by the
observation after Lemma~\ref{e:curve} a positive $t_i m$ or
$t_i u$ belongs to a fixed finite set. Passing to a subsequence
with nondecreasing positive factors $m$ or $u$ gives a contradiction.
This proves the surface case and reduces the threefold case to
Proposition~\ref{e:surface}.
\end{proof}

\subsection{Numerically trivial surface pairs}

Here the nef parts are nef over the ground field. We use two
successive extractions as in \cite[proof of Lemma~4.5]{YYZ}.

\begin{corollary}\label{e:rounding}
For generalized lc surfaces with coefficients and weights in
fixed DCC sets, if the coefficient of a $\Q$-Cartier prime tends
to one, we may eventually raise it to one preserving generalized lc.
\end{corollary}
\begin{proof}
Delete the prime and take its threshold. This lies between the
given coefficient and one, hence eventually equals one by the
surface case of Theorem~\ref{e:threshold}.
\end{proof}

\begin{lemma}\label{e:two}
On projective $\Q$-factorial generalized klt surfaces of Picard
number one with numerically trivial adjoint and coefficients and
weights in fixed DCC sets, the coefficients of two distinct
boundary curves cannot both tend to one.
\end{lemma}
\begin{proof}
Order the curves $E,C$ so that $E\equiv uC$, $0<u\leq1$. Raise
$e$ to one by Corollary~\ref{e:rounding} and lower $c$ to
$d=c-u(1-e)$, where $e,c$ are their coefficients. The adjoint
remains numerically trivial. As $d<1$ tends to one we can take
a positive strictly increasing subsequence. But $E\cdot C>0$,
so adjunction to $E^\nu$ and the observation after
Lemma~\ref{e:curve} give only finitely many possibilities for $d$.
\end{proof}

\begin{proposition}\label{e:surface}
For projective generalized lc surfaces with
$K_X+B+\mathbf N_X\equiv0$ and coefficients and weights in fixed
DCC sets, the boundary coefficients and the weights of numerically
nontrivial nef summands belong to a fixed finite set.
\end{proposition}
\begin{proof}
Take generalized dlt modifications by Proposition~\ref{e:mod}.
This only adds the coefficient one. If finiteness fails, choose
a sequence with a strictly increasing coefficient or weight as in
the statement. Denote the corresponding prime or trace by $P$.
For a nef Cartier divisor $N$ on a higher model $g\colon W\to X$
and an ample Cartier divisor $H$, the integer
$N_X\cdot H=N\cdot g^*H$ is nonnegative, and positive if
$N\not\equiv0$ by the index theorem since $(g^*H)^2>0$ and
$N^2\geq0$. This holds after any birational contraction.

\emph{Reduction to Picard number one.}
Decrease the chosen number by a small $\delta>0$. This preserves
generalized lc by \eqref{e:defect}. Run the program of
Lemma~\ref{e:steps} for the new adjoint, numerically $-\delta P$.
Each birational step is crepant for the original adjoint by
Lemma~\ref{pre:comparison}, so the numerical relation persists.
A chosen boundary prime survives since $P$ is positive on the
ray and a contracted curve has negative square. Thus $P$ always
has positive ample degree. As the Picard number drops, we reach
a contraction to a curve or a point.

In the former case $P$ has positive degree on a general fiber,
so Lemma~\ref{e:curve} for the original pair excludes all but
finitely many indices. If a prime $S$ of coefficient one occurs,
consider it just before its contraction or, if it survives, on
the final surface of Picard number one. Then $P\cdot S>0$ and
$P\ne S$ in the boundary case. Adjunction to $S^\nu$ gives the
same contradiction. Thus we may assume the original round downs
empty. By crepancy we now have generalized klt pairs of Picard
number one. Since $B+\mathbf N_X$ has positive ample degree,
$-K_X$ is ample.

\emph{Extraction.}
If the ordinary pairs $(X,0)$ are $\epsilon$-lc along a subsequence
for some $\epsilon>0$, Alexeev's boundedness theorem gives ample
Cartier divisors $H$ with $-K_X\cdot H$ bounded. Apply
\cite[\S0.7, Theorem~6.9 and proof of Theorem~6.11]{Alexeev}
with zero boundary and strict lower bound $\epsilon/2$ on the
minimal resolutions. In
\begin{equation}\label{e:bounded}
       -K_X\cdot H=\sum b_i(D_i\cdot H)+\sum\mu_j(N_{j,X}\cdot H)
\end{equation}
the left side is integral and the multiplicities on the right are
nonnegative integers with the chosen one positive. This contradicts
Lemma~\ref{e:arithmetic}.

Thus we may choose exceptional primes $E$ with $A(E,X,0)\to0$.
Extract $E$ alone by Proposition~\ref{e:mod}. Its crepant
coefficient $e$ satisfies
\[
              0<1-e=A(E,X,B,\mathbf N)\leq A(E,X,0)\longrightarrow0.
\]
Pass to a subsequence with $e$ positive and strictly increasing
and adjoin these values to the DCC set. Apply the reduction above
with $P=E$. The Picard number is two, so after excluding fibrations
one contraction gives a surface $T'$ of Picard number one on which
$E$ survives with coefficient $e$.

\emph{The second extraction.}
Repeat the argument on $T'$ with this increasing coefficient,
obtaining $T'\xleftarrow{g}U\xrightarrow{h}V$. Here $g$ extracts
$C$ with crepant coefficient $c$ strictly increasing to one, and
$h$ contracts the other ray. Adjoin these $c$ to the DCC set.
Since $C$ survives on $V$, Lemma~\ref{e:two} forces $h$ to
contract $E$ for large indices, and only $E$ by negative
definiteness.

Raise $e$ on $T'$ and $c$ on $V$ to one by
Corollary~\ref{e:rounding}, obtaining generalized lc adjoints
$L'_{T'},L'_V$. On $U$ raise both coefficients to one and
denote the resulting adjoint by $D$. Then
\[
      D=g^*L'_{T'}+(1-c')C=h^*L'_V+(1-e')E,\qquad c',e'\leq1 ,
\]
where $c',e'$ are the corresponding crepant coefficients.
Since $C^2,E^2<0$, $D$ is nonpositive on both rays of $\NE(U)$.
Yet $D\equiv(1-c)C+(1-e)E$ has positive ample degree.
This contradiction proves the proposition and completes the
proof of Theorem~\ref{e:threshold}.
\end{proof}

\section{Termination over a projective base}\label{f:section}

We take $T$ projective unless otherwise specified. All varieties
are projective over $T$ and positivity is relative to $T$.

\begin{theorem}\label{f:termination}
Let $(X,B)$ be an lc threefold pair with $X$ $\Q$-factorial and
klt. If $D=K_X+B$ is pseudo-effective, every $D$-MMP terminates.
\end{theorem}

An auxiliary program with scaling, even if infinite, will give a
weak Zariski decomposition of $D$. Returning to the given program,
we shall vary the boundary and the nef part together so as to keep
all the prescribed rays negative.

\subsection{Scaling}

Over any quasi-projective base, birational pullback and pushforward
between $\Q$-factorial models preserve pseudo-effectivity. Indeed
they preserve effectivity and act on numerical classes by the
observation preceding Lemma~\ref{c:floorprogram}. A pseudo-effective
divisor cannot be anti-ample over a fiber type contraction.
By openness of ampleness it suffices to consider an effective
divisor, and a contracted curve passes through any closed point
outside its support.

\begin{lemma}\label{f:parameters}
Let $(X,B)$ be as above, with no assumption on pseudo-effectivity.
Suppose $D+H$ is nef and either $H$ is ample or $H\geq0$ and
$(X,B+H)$ is dlt. A $D$-MMP with scaling of $H$ can be continued
whenever $D$ is not nef. If it is infinite the scaling numbers
tend to zero and $D$ is pseudo-effective.

In the second case this holds also over a quasi-projective base
provided Proposition~\ref{d:poly} applies on each model and
negative steps exist and preserve $\Q$-factorial dlt pairs.
\end{lemma}
\begin{proof}
In the second case $(X,B)$ is dlt and we keep $H$. Otherwise
$H$ is ample. By Lemma~\ref{pre:perturb} take $H\geq0$ up to real
linear equivalence over $T$, with $(X,B+H)$ lc. This preserves
the scaling numbers and rays since the equivalence persists
under pushforward.

Write $X_1=X$, $D_i=K_{X_i}+B_i$ and $\lambda_0=1$. Suppose
$D_i+\lambda_{i-1}H_i$ is nef with lc pair and $D_i$ is not nef.
Put
\[
 \lambda_i=\min\{t\in[0,\lambda_{i-1}]\mid D_i+tH_i\text{ is nef}\},
 \qquad P_i=D_i+\lambda_iH_i .
\]
Then $\lambda_i>0$. Since $H_i\geq0$, the segment lies in the
rational polytope of lc boundaries on this support. Of the finitely
many ray inequalities for nefness there (Proposition~\ref{d:poly}),
one is an equality at $\lambda_i$ and fails immediately to the left.
Thus a $D_i$-negative, $P_i$-trivial ray exists.

Let $X_i\to Z_i$ contract any such extremal ray by
Proposition~\ref{d:steps} or by hypothesis. Then
\begin{equation}\label{f:sign}
         D_i+tH_i\equiv_{Z_i}(1-t/\lambda_i)D_i .
\end{equation}
At a birational step the pullbacks of $P_i$ and its transform
agree by Lemma~\ref{pre:comparison}. Thus nefness and log
canonicity persist at $\lambda_i$, giving the induction.

Suppose the program is infinite and $0<u<\lim\lambda_i$, cf.\
\cite[proof of Theorem~6.6, Step~1]{HNT}. If $(X,B+H)$ is dlt,
put $\Theta=B+uH$. Otherwise $H$ is ample. Apply
Lemma~\ref{e:steps} with ample divisor $uH$ to obtain a klt
boundary $\Delta$ with $K_X+\Delta\sim_{\R,T}D+uH$. Then
$\Theta=(\Delta+B+uH)/2$ gives a klt pair by convexity.
In either case $(X,\Theta)$ is dlt and by \eqref{f:sign} every
step is a step for $K_X+\Theta$. Every flipped curve $C^+$ lies
in $\Supp H_{i+1}\subseteq\Supp\Theta_{i+1}$ since
\[
       \lambda_iH_{i+1}\cdot C^+=-D_{i+1}\cdot C^+<0 .
\]
Divisorial steps decrease the Picard number and flips preserve
it. The remaining flips contradict Proposition~\ref{c:termination}.

Thus $\lambda_i\to0$. At $t=\lambda_i$ the pullback difference
for each step $j<i$ is $1-\lambda_i/\lambda_j$ times that for
$D_j$, by crepancy at $\lambda_j$. Summing on a common resolution
with maps $p_i,q_i$ to $X,X_i$ gives
\begin{equation}\label{f:scaled}
     p_i^*(D+\lambda_iH)=q_i^*P_i+E_i,\qquad E_i\geq0 .
\end{equation}
Nef classes are pseudo-effective by ample approximation.
Push down to $X$ and let $i\to\infty$.
\end{proof}

\subsection{Weak Zariski decomposition}

\begin{lemma}\label{f:terminal}
Every sequence of flips of a $\Q$-factorial terminal threefold
pair $(V,\Psi)$ terminates.
\end{lemma}
\begin{proof}
The pair is klt by \cite[Corollary~2.30(1)]{Kol}. By
Proposition~\ref{c:termination} eventually no flipping curve
lies in the boundary. Hence the boundary has nonnegative degree
on each remaining flipping ray. By Lemma~\ref{pre:comparison}
these are $K$-flips of terminal varieties.

Following Shokurov \cite[(2.15)--(2.17)]{ShokurovNonvanishing},
cf.\ \cite[Theorem~6.17 and Definition~6.20]{KM} and \cite[Lemma~6.5]{HNT}, put
\[
 d(U)=\#\{E\text{ exceptional over }U\mid A(E,U,0)<2\}.
\]
For $U$ terminal all these places appear on any resolution
$g\colon W\to U$, since $K_W-g^*K_U\geq0$ and places exceptional
over $W$ have log discrepancy at least two \cite[(2.10.1)]{Kol}.
A flip $U\dashrightarrow U^+$ preserves the set of exceptional
places and their log discrepancies do not decrease. Blow up the
generic point of a flipped curve, regular on $U^+$ by
\cite[Corollary~2.30(1)]{Kol}. This gives a place of log discrepancy
two over $U^+$ and strictly less than two over $U$ by
Lemma~\ref{pre:comparison}. Thus $d(U^+)<d(U)$.
\end{proof}

\begin{lemma}\label{f:limit}
Let $(W,G+\Psi)$ be a $\Q$-factorial lc threefold pair with
$G,\Psi\geq0$ and $(W,\Psi)$ terminal. Suppose
$N=K_W+G+\Psi$ is the limit in $N^1(W/T)$ of direct images
$\widetilde N_i=(a_i)_*L_i$ of nef real Cartier divisors under projective
birational morphisms $a_i\colon U_i\to W$ with $U_i$ normal.
Assume for each $i$ that $a_i^*\widetilde N_i=L_i$ over some neighborhood
of $\Supp G$. Then an $N$-MMP reaches a nef divisor after finitely
many flips disjoint from $\Supp G$ and its transforms.
\end{lemma}
\begin{proof}
If $N$ is not nef, take any negative extremal ray $R$ and its
contraction by Theorem~\ref{d:cone} and Proposition~\ref{d:steps}.
Choose $i$ with $\widetilde N_i\cdot R<0$. By negativity
$F_i=a_i^*\widetilde N_i-L_i$ is effective and exceptional. For each curve
on $R$, a curve dominating it on $U_i$ has negative $F_i$-degree.
Thus all contracted curves lie in $a_i(\Supp F_i)$, a closed set
of codimension at least two disjoint from $\Supp G$. By connectedness
of fibers the contraction is small and the flip identifies
neighborhoods of the two supports.

Since $G\cdot R=0$, this is also a $(K_W+\Psi)$-flip. Both
singularity conditions persist. Smallness identifies the numerical
divisor spaces. For each $i$ pull $L_i$ back to a resolution
dominating $U_i$ and the new model. Its direct image there is the
transform of $\widetilde N_i$, and the pullback equality holds on the common
open set near $\Supp G$, shrunk for this $i$. Thus we can continue,
and Lemma~\ref{f:terminal} proves the assertion.
\end{proof}

We use a weak Zariski decomposition \cite[Definition~1.3]{BirkarWZD},
cf.\ \cite[\S6.5]{DasWaldron}, with the following additional
property of the nef part.

\begin{proposition}\label{f:decomposition}
For $D$ as in Theorem~\ref{f:termination} there are a $\Q$-factorial
model $Y$, a common resolution $p\colon U\to X$, $q\colon U\to Y$
and equalities of real divisors
\begin{equation}\label{f:decomp}
 p^*D=q^*N'+E,\qquad E\geq0,\qquad N'=\sum_j\mu_jN_j ,
\end{equation}
where $\mu_j>0$ and the $N_j$ are nef Cartier divisors on $Y$.
In particular $D=M+\mathbf P_X$ with $M=p_*E\geq0$ and
$\mathbf P=\sum_j\mu_j\overline{N_j}$.
\end{proposition}
\begin{proof}
By Proposition~\ref{e:mod} we may assume $(X,B)$ dlt, since a
decomposition for a crepant pullback gives one for $D$.
Choose $H\geq0$ ample with $D+H$ nef and $(X,B+H)$ dlt with the
same round down by Lemma~\ref{pre:perturb}. Run the program of
Lemma~\ref{f:parameters}. If it terminates, pseudo-effectivity
excludes a fiber type contraction. Take the last adjoint for
$N'$ and sum the step comparisons.

Suppose the program is infinite. We adapt
\cite[proof of Theorem~6.6, Steps~2--4]{HNT} and
\cite[proof of Lemma~7.8, Steps~2--4]{YYZ}. We shall use a single
terminalization.
Write $S_i=\lfloor B_i\rfloor$. By Theorem~\ref{ch:special}
and $\lambda_i\searrow0$, choose $m$ with $\lambda_m<\lambda_{m-1}$
such that from $X_m$ on all steps are flips missing the round
down on both sides. Put
\[
              C_i=B_i-S_i+\lambda_iH_i\qquad(i\geq m).
\]
Every step before $X_m$ is strictly negative at $\lambda_m$
by \eqref{f:sign}. Thus $(X_m,S_m+C_m)$ is dlt with round down
$S_m$, so $(X_m,C_m)$ is klt. On a common resolution of
$X_i,X_{i+1}$ with projections $a,b$ we have
$a^*S_i=b^*S_{i+1}$. Crepancy at $\lambda_i$ gives
\[
 a^*(K_{X_i}+C_i)-b^*(K_{X_{i+1}}+C_{i+1})
      =(\lambda_i-\lambda_{i+1})b^*H_{i+1}\geq0 .
\]
Consequently all $(X_i,C_i)$ are klt. Their log discrepancies
are nondecreasing and the exceptional places are the same by
smallness. Hence the sets of exceptional places with
$A(E,X_i,C_i)\leq1$ decrease and stabilize by Lemma~\ref{ch:count}.

Fix $r\geq m$ after stabilization. By Lemma~\ref{c:extract}
take a crepant terminalization
$\pi\colon(W,\Psi_r)\to(X_r,C_r)$ extracting precisely this
set, including the places of log discrepancy one. Put
$G=\pi^*S_r$. For $i\geq r$ take a common resolution
$a_i\colon U_i\to W$, $b_i\colon U_i\to X_i$ and write
\[
     L_i=b_i^*P_i,\qquad \widetilde N_i=(a_i)_*L_i=K_W+G+\Psi_i .
\]
Since $b_i^*S_i=a_i^*G$, at each prime $F$ of $W$ we have
$\mult_F\Psi_i=1-A(F,X_i,C_i)$. This is nonnegative by
stabilization for exceptional primes and by smallness for the
others. Thus $\Psi_i$ decreases on the support of $\Psi_r$ to
$\Psi\geq0$. The pair $(W,\Psi)$ is terminal and $(W,G+\Psi)$
is lc since $K_W+G+\Psi_r=\pi^*P_r$.

By \eqref{f:scaled} starting at $X_r$,
\[
            a_i^*\pi^*(D_r+\lambda_iH_r)\geq L_i .
\]
The flips from $X_r$ to $X_i$ identify neighborhoods of $S_r$
and $S_i$, so equality holds over such a neighborhood.
Pushing down by $a_i$ and pulling back there gives
$a_i^*\widetilde N_i=L_i$ near $\Supp G$. Pushing down the inequality
and passing to the limit gives $\pi^*D_r\geq N=K_W+G+\Psi$.
Lemma~\ref{f:limit} gives a nef transform $N'$ on $Y$.
On a common resolution mapping also by $w$ to $W$ we obtain
\[
       p^*D\geq(\pi w)^*D_r\geq w^*N\geq q^*N'
\]
by comparison for the two finite programs.

In either case $N'=K_Y+\Omega$ is a nef lc adjoint on a
$\Q$-factorial klt variety. The lc boundaries supported on
$\Supp\Omega$ form a rational polytope, as one sees on a log
resolution. Thus Proposition~\ref{d:poly} allows us to write $\Omega=\sum_j a_j\Omega_j$
as a convex combination of rational boundaries with $a_j>0$
and $K_Y+\Omega_j$ nef. Take $N_j=r_j(K_Y+\Omega_j)$ Cartier
and $\mu_j=a_j/r_j$. This proves \eqref{f:decomp}. The $q^*N_j$
represent the nef part over $X$.
\end{proof}

\subsection{Lifting a flip}

We lift each prescribed flip to a finite sequence of steps, called
a block, on a generalized dlt modification as in
Proposition~\ref{e:mod}. Compare \cite[Lemma~2.19]{ChenTsakanikas}
and \cite[Lemma~8.3]{YYZ}.

\begin{lemma}\label{f:lift}
Let $(X,\Delta,\mathbf N)$ be generalized lc with $X$ a
$\Q$-factorial klt threefold, and $L=K_X+\Delta+\mathbf N_X$.
Let $X\dashrightarrow X^+$ be an $L$-flip over $Z$ and
$h\colon Y\to X$ a generalized dlt modification.
An $L_Y=h^*L$-MMP over $Z$ is nonempty and terminates on a
generalized dlt modification $h^+\colon Y'\to X^+$. Its exceptional
primes are precisely the surviving $h$-exceptional primes.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{e:steps} on $X$ over $Z$ with ample divisor
$-L/2$, prescribing the $h$-exceptional primes. For the resulting
klt boundary $\Gamma$ write
\[
      K_Y+\Theta=h^*(K_X+\Gamma)\sim_{\R,Z}\tfrac12 L_Y .
\]
Every $h$-exceptional prime $E$ has coefficient $1-A(E,X,\Gamma)>0$.
Thus $\Theta\geq0$ and $(Y,\Theta)$ is klt. Run the $L_Y$-MMP
by Lemma~\ref{e:steps}, preserving generalized dlt. Since the
equivalence persists by pushforward, all steps are steps for
this one klt pair.

Since $Y\to Z$ is birational, every real Cartier divisor is
real linearly equivalent over $Z$ to an effective divisor.
Indeed for a Cartier divisor the direct image of its invertible
sheaf has rank one and acquires a section after an ample twist.
Take positive real combinations. Thus Proposition~\ref{c:termination}
gives a nef endpoint $Y'$. At least one step is necessary, since
a curve dominating a flipping curve has negative $L_Y$-degree.

Every prime of $X$ or $X^+$ dominates a prime of $Z$, hence
occurs on $Y'$. The only other primes of $Y'$ are the surviving
$h$-exceptional primes, still of coefficient one. On a common
resolution $q,r$ of $Y',X^+$ carrying $\mathbf N$ put
\[
                  F=q^*L_{Y'}-r^*L^+ .
\]
We have $r_*F=0$. Since the nef traces cancel, $q_*F$ is supported
on these surviving primes with coefficients
$A(E,X^+,\Delta^+,\mathbf N)\geq0$ by \eqref{e:comparison}.
Now $F$ is $r$-nef and $-F$ is $q$-nef.
Negativity in both directions gives $F=0$. As $L^+$ is ample
over $Z$, $r$ contracts every curve in each connected fiber of
$q$. Hence $r$ factors through $q$, giving the required crepant
morphism $h^+$.
\end{proof}

\subsection{Increasing the threshold}

We follow \cite[proof of Theorem~1]{HaconMoraga},
\cite[Lemma~2.20 and Theorem~4.1]{ChenTsakanikas} and
\cite[Lemma~8.5]{YYZ}. On a $\Q$-factorial klt threefold $X$
take $B,M\geq0$ and a nef part $\mathbf P$. Put
\[
        Q_X=M+\mathbf P_X,\qquad G_X(u)=K_X+B+uQ_X .
\]
The pair at $u\geq0$ has boundary $B+uM$ and nef part $u\mathbf P$.

\begin{lemma}\label{f:increase}
Suppose the pair at $s\geq0$ is generalized lc and there is an
infinite sequence of $G_X(s)$-flips on whose flipping rays the
transforms of $Q_X$ are negative. Then there are data
$(Y,B',M',\mathbf P)$ satisfying the same hypotheses at some
$t>s$. Moreover $(Y,B')$ is klt, $t$ is the finite generalized
lc threshold of $(M',\mathbf P)$ with respect to $(Y,B')$, and
the nonzero coefficients of $B',M'$ occur in $B,M$, respectively.
\end{lemma}
\begin{proof}
Take a generalized dlt modification at $s$ by
Proposition~\ref{e:mod}. By Lemmas~\ref{e:steps} and~\ref{f:lift}
lift the flips successively, beginning each block at the endpoint
of the preceding one. The blocks give an infinite program for one
generalized dlt pair, since each is nonempty and its rays are
extremal over $T$ by Lemma~\ref{pre:face}. By Picard number and
Theorem~\ref{e:special}, eventually all steps are flips disjoint
from the round down on both sides. Start at a block from which
this holds.

On its initial modification $Y$ the boundary is
$\Delta_Y=B_Y+sM_Y+\sum E$, with strict transforms $B_Y,M_Y$
and exceptional primes $E$. Let $S=\lfloor\Delta_Y\rfloor$.
Delete from both $B_Y,M_Y$ every term on $S$, even when $s=0$,
to obtain $B',M'$. Then $\Delta_Y-S=B'+sM'$ gives a generalized
klt pair at $s$, since every lc center lies in $S$. In particular
$(Y,B')$ is klt by \eqref{e:defect}. The transforms of $S$ have
degree zero on all remaining flipping and flipped curves, so
the same maps are flips for $G_Y(s)=K_Y+B'+sQ_Y$,
where $Q_Y=M'+\mathbf P_Y$.

Consider any remaining block starting at $h\colon V\to X_i$,
over the base $Z_i$ of the given flip. Write $Q_V,S_V$ for the
transforms of $Q_Y,S$. By $\rho(X_i/Z_i)=1$ and the two negative
degrees downstairs,
\[
       h^*G_{X_i}(s)\equiv_{Z_i}c_i h^*Q_{X_i}
                     =c_i(Q_V+F_i),\qquad c_i>0 .
\]
Here $F_i$ is supported on $S_V$. Indeed $S_V$ is the round down of the
crepant boundary at $s$ before deletion, since all intervening
steps are small. It contains every $h$-exceptional prime. At every other prime the two terms
$h^*Q_{X_i}$ and $Q_V$ differ only by the deleted terms of
$M_Y$, since primes downstairs correspond across blocks by
Lemma~\ref{f:lift} and the nef part is fixed. The proportionality
persists throughout the block by numerical pushforward over $Z_i$.
On each flipping ray the transform of the left side is negative
and that of $F_i$ has degree zero. Hence $Q_V$ and its transforms
are negative on all these rays.

On a log resolution $f\colon W\to Y$ of $(Y,B'+M')$ carrying
$\mathbf P$, the crepant boundary has simple normal crossings
support and varies with slope $J=f^*Q_Y-\mathbf P_W\geq0$
by \eqref{e:defect}. This slope is nonzero, for otherwise $Q_Y$
would be nef. Since the pair at $s$ is now generalized klt,
the threshold is
\[
          t=\min_{E\subset\Supp J}
                    \frac{A(E,Y,B')}{\mult_E J}>s .
\]
At $t$ the pair is generalized lc. The transforms of
$G_Y(t)=G_Y(s)+(t-s)Q_Y$ remain negative on every flipping ray.
By proportionality over each contraction and
Lemma~\ref{pre:comparison} these are the same flips at $t$,
preserving generalized lc by \eqref{e:comparison}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{f:termination}]
Suppose the prescribed program is infinite. Discard the initial
segment through the last divisorial step, if any. On the resulting
model $X$ the adjoint is still pseudo-effective. Apply
Proposition~\ref{f:decomposition} on this model and fix
\[
        D=M+\mathbf P_X,\qquad
        \mathbf P=\sum_j\mu_j\overline{N_j}.
\]
The equality persists under flips by smallness. Thus
$G_X(0)=Q_X=D$ satisfies both sign conditions of
Lemma~\ref{f:increase}. Apply it first at zero and then at
each successive threshold.

We obtain strictly increasing finite thresholds. Only strict
transform and deletion change $B,M$, so their coefficients stay
in two fixed finite sets. Each threshold starts with an ordinary
klt pair and empty nef part. The testing weights are always the
original $\mu_j$, since on higher models we pull back the same
$N_j$. This contradicts Theorem~\ref{e:threshold}.
\end{proof}

\begin{corollary}\label{f:scaling}
Let $(X,B)$ be lc with $X$ a $\Q$-factorial klt threefold. If
$H$ is ample and $D+H=K_X+B+H$ is nef, a $D$-MMP with scaling
of $H$ exists and every such program terminates. It ends with
a nef adjoint if $D$ is pseudo-effective and a Mori fiber space
otherwise. For a dlt pair the nef outcome is a log minimal model.
\end{corollary}
\begin{proof}
Apply Lemma~\ref{f:parameters} and Theorem~\ref{f:termination}.
Pseudo-effectivity excludes a fiber type step. Conversely a nef
endpoint gives pseudo-effectivity on $X$ by summing the step
comparisons at zero. Log discrepancies increase strictly at the
step contracting each prime.
\end{proof}

\section{Quasi-projective bases and perfect fields}\label{g:section}

Let $f\colon X\to T$ be projective with $T$ normal and
quasi-projective. We may assume $f$ is a contraction. Indeed the
finite map $s$ from the Stein image to $T$ changes neither the
vertical curves nor the relative numerical spaces. Relative
generation is unchanged since $s^*s_*\mathcal F\to\mathcal F$
is surjective. Every contraction over $T$ is over the Stein image,
since each connected fiber maps to a point there.

\subsection{Completion}
Let $k$ be algebraically closed of characteristic $p>0$. Fix a
normal projective completion $P$ of $T$. We adapt the arguments of
\cite[Proposition~2.10, Lemmas~4.3--4.4, Proposition~4.5 and
proof of Theorem~5.2, Step~2]{HNT}.

\begin{lemma}\label{g:completion}
Let $(X,\Gamma)$ be a $\Q$-factorial klt threefold pair with
$K_X+\Gamma$ nef over $T$. There is a $\Q$-factorial klt pair
$(V,\Gamma_V)$ projective over $P$ with $V\times_P T=X$,
$\Gamma_V$ the closure of $\Gamma$ and $K_V+\Gamma_V$ nef over $P$.
\end{lemma}
\begin{proof}
Normalize the closure of a relative projective embedding of $X$
in $\P^n_P$, obtaining $U$. On a log resolution $\pi\colon W\to U$
of $U$ and the closure of $\Gamma$, let $\Gamma_W$ be the strict
transform of the boundary plus $(1-\eta)\sum E$, summed over
the exceptional primes.
For $0<\eta\ll1$ the resulting pair $(W,\Gamma_W)$ is klt and
over $X$ we have
\[
 K_W+\Gamma_W=\pi^*(K_X+\Gamma)+\sum_E(A(E,X,\Gamma)-\eta)E
\]
where the sum runs over primes meeting $\pi^{-1}X$ and all
exceptional coefficients are positive.

Run the program over $U$ with ample scaling by
Corollary~\ref{f:scaling}. All steps are birational and the
equality persists by pushforward. At the nef endpoint the
exceptional sum over $X$ vanishes by negativity. The resulting
morphism is small over $X$, hence an isomorphism there since
a relatively ample divisor is the pullback of its pushforward
by $\Q$-factoriality of $X$.

Discard the remaining exceptional boundary and run the program
over $P$ with ample scaling. No negative contraction can contract
a curve over $T$. Thus all steps are isomorphisms there and a
fiber type contraction is impossible. Corollary~\ref{f:scaling}
gives the assertion.
\end{proof}

\begin{proposition}\label{g:free}
Theorem~\ref{d:bpf} holds over $T$.
\end{proposition}
\begin{proof}
In the notation of that theorem write $L\sim_{\Q,T}K_X+\Gamma$
with $\Gamma$ rational and big over $T$ and $(X,\Gamma)$ klt.
Indeed, as in its proof we can make the boundary rational and
the difference ample, then apply Lemma~\ref{pre:perturb}.

Take a nef completion by Lemma~\ref{g:completion}. Since $\Gamma$
is big on the generic fiber, so is $\Gamma_V$. Thus
$\Gamma_V\sim_{\Q,P}A+E$ with $A$ ample over $P$ and $E\ge0$.
Indeed for a relatively ample Cartier divisor $J$ and $m$
sufficiently divisible the direct image of $\OO_V(m\Gamma_V-J)$
has positive rank, hence a nonzero section after an ample twist
from $P$. Apply Theorem~\ref{d:bpf}
to $K_V+\Gamma_V$ and the klt boundary
$(1-\delta)\Gamma_V+\delta E$ for $0<\delta\ll1$, and restrict to $T$.
\end{proof}

\begin{lemma}\label{g:short}
Let $X$ be a $\Q$-factorial klt threefold, $(X,B)$ lc and
$D=K_X+B$. If $A$ is ample over $T$ and $D+A$ is nef but
not ample over $T$, there is a vertical rational curve $C$
with $(D+A)\cdot C=0$ and $0<-D\cdot C\le4$.
\end{lemma}
\begin{proof}
For $0<\delta<1/2$ choose $\Phi,H\ge0$ with $(X,\Phi+H)$ klt and
\[
           \Phi\sim_{\R,T}B+\delta A,\qquad
           H\sim_{\R,T}(1-\delta)A .
\]
Indeed, start with $(1-\eta)B$ for $0<\eta\ll\delta$ and apply
Lemma~\ref{pre:perturb} successively to $\delta A+\eta B$ and
$(1-\delta)A$. By Lemma~\ref{g:completion} take a completion on
which $L=K_V+\Phi+H$ is nef over $P$, keeping the notation for
closures.

Run the $(K_V+\Phi)$-MMP over $P$ with scaling of $H$.
As long as $X$ is unchanged the scaling number is one. Indeed,
if $K_V+\Phi+tH$ were nef over $T$ for some $t<1$, adding
$(1-t)H$ would make $L$ ample over $T$. Lemma~\ref{f:parameters}
excludes an infinite sequence with scaling number one. Since
$K_X+\Phi$ is not nef over $T$, we reach a first contraction
$h\colon V_i\to Z$ contracting a curve over $T$. Its ray is
$L$-trivial and absolute extremal by Lemma~\ref{pre:face}.

In the birational case $Z\times_P T$ meets $h(\Exc h)$.
Apply Lemma~\ref{d:length} over this open set, or
Lemma~\ref{d:fiber} in the fiber type case. We obtain a rational
curve $C_\delta\subset X$ with
\[
 (D+A)\cdot C_\delta=0,\qquad
 0<(1-\delta)A\cdot C_\delta=-(K_X+\Phi)\cdot C_\delta\le4 .
\]
Since $A\cdot C_\delta<8$ and $mA-J$ is ample over $T$ for any
fixed Cartier divisor $J$ and $m\gg0$, only finitely many classes
occur by Section~\ref{pre}. Take a class occurring along a sequence
$\delta\to0$.
\end{proof}

\begin{proposition}\label{g:cone}
For a $\Q$-factorial klt threefold $X$ projective over $T$ and
an lc pair $(X,B)$, the conclusions of Theorem~\ref{d:cone}
hold over $T$. In particular Proposition~\ref{d:poly} applies.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{d:separation} with Lemma~\ref{g:short}, and
vary the ample divisor in \eqref{d:finite}.
\end{proof}

\subsection{Extension of the ground field}
Let $k$ be perfect of characteristic $p>0$. A bar denotes
extension to an algebraic closure. The algebraic closures of
$k$ in $k(X)$ and $k(T)$ agree since algebraic constants are
regular by normality and $f_*\OO_X=\OO_T$. Passing to this
finite separable field divides intersection degrees and degrees
of constant fields by the same factor. We may thus assume $X,T$
and all intermediate contraction targets geometrically integral.

Normality persists and a log resolution pulls back to one with
the same discrepancies above each prime. Thus klt and lc persist.
Each geometric stratum of the coefficient-one part of the crepant
boundary dominates a stratum over $k$, so every geometric lc
center maps onto an lc center \cite[(2.10.1)]{Kol}. Hence in the
dlt case the simple normal crossings locus still meets every
lc center. However $\Q$-factoriality may be lost.

\begin{lemma}\label{g:small}
For an lc threefold $(X,B)$ there is a projective crepant
$\Q$-factorial dlt modification $q\colon(Y,B_Y)\to(\bar X,\bar B)$.
We may take $q$ small if the pair is klt or $\Q$-factorial dlt.
\end{lemma}
\begin{proof}
Use the proof of Proposition~\ref{e:mod} with zero nef part.
Over $\bar X$ we can run the program by Lemma~\ref{c:floorprogram},
since the effective exceptional sum is supported on the round
down. Only lc places are extracted, giving smallness in the klt
case. For a $\Q$-factorial dlt pair apply this to $(\bar X,0)$,
which is klt. Any such small morphism is crepant for $\bar B$
and an isomorphism over the simple normal crossings locus by
local factoriality. Each lc center upstairs dominates an lc
center downstairs, proving dlt.
\end{proof}

For a proper integral curve $C$ put $k_C=H^0(C^\nu,\OO_{C^\nu})$.
For each component $\gamma$ of $\bar C$ and real Cartier divisor
$L$ we have
\begin{equation}\label{g:degree}
         L\cdot_k C=[k_C:k]\,\bar L\cdot_{\bar k}\gamma .
\end{equation}
Indeed $C^\nu$ is smooth and geometrically integral over $k_C$,
and its conjugates give the normalization of $\bar C$ with equal
component degrees. Conversely every geometric curve arises this
way by descending the reduced union of its finitely many conjugates,
irreducible over $k$ by transitivity. Thus extension preserves and
detects nefness.

\begin{proposition}\label{g:ground}
Let $X$ be a normal threefold projective over $T$.
\begin{enumerate}
\item For $(X,B)$ lc, Theorem~\ref{main:mmp}\textup{(i)} holds.
\item For $(X,\Delta)$ klt and $L$ nef over $T$ and $\Q$-Cartier,
if $L-(K_X+\Delta)$ is nef and big over $T$, then $L$ is
semiample over $T$.
\end{enumerate}
\end{proposition}
\begin{proof}
For (i) take $q$ as in Lemma~\ref{g:small}. By \eqref{g:degree}
the dual of pullback
\[
            N_1(Y/\bar T)\longrightarrow N_1(X/T)
\]
sends $[G]$ to $d[C]/[k_C:k]$ if $G$ maps with degree $d$ onto
a component of $\bar C$, and to zero if $q$ contracts $G$.
The image of $\NE(Y/\bar T)$ is dense in $\NE(X/T)$ since every
vertical curve lifts up to a positive multiple.

Put $D=K_X+B$ and fix $A$ ample over $T$. An extremal ray negative
for $q^*(\bar D+\bar A)$ is negative for $q^*\bar D=K_Y+B_Y$.
By Proposition~\ref{g:cone} it is generated by a rational curve
$G$ of length at most four. Its image is a rational curve by
L\"uroth's theorem, so $C^\nu$ has genus zero over $k_C$, and
\[
 0<\frac{A\cdot_k C}{[k_C:k]}<\frac{-D\cdot_k C}{[k_C:k]}
       =\frac{-q^*\bar D\cdot G}{d}\le4 .
\]
For any Cartier divisor $M$ choose $m$ with $mA\pm M$ ample
over $T$. By \eqref{g:degree}, $M\cdot_k C/[k_C:k]$ is an integer
of absolute value less than $4m$. Taking a basis gives finitely
many classes $[C]/[k_C:k]$. Their rays and $\NE(X/T)_{D+A\ge0}$
form a closed sum by compactness on an ample slice. It contains
the images of all extremal rays upstairs, hence of the whole
cone by taking an ample slice on $Y$. This proves (i).

For (ii) take a small $q$ for $(\bar X,\bar\Delta)$. The nef
and big difference remains nef and big under pullback. For
bigness it suffices to pull back a relatively ample Cartier
divisor $H$ from $\bar X$. For $J$ ample Cartier on $Y$, the rank one
sheaf $q_*\OO_Y(-J)$ has a nonzero section after twisting by
$mH$ for $m\gg0$ and then from $\bar T$.
Apply Proposition~\ref{g:free} to $q^*\bar L$. By the projection
formula the relative sections of a divisible multiple come from
$\bar X$ and generate there by surjectivity of $q$. Relative
evaluation commutes with flat base change, so generation descends
by faithful flatness.
\end{proof}

\subsection{Contractions}
Let $(X,B)$ and $D$ be as in Theorem~\ref{main:mmp}.

\begin{lemma}\label{g:steps}
Every $D$-negative extremal ray $R$ has a contraction $g\colon X\to Z$
of relative Picard number one. Every real Cartier divisor trivial
on $R$ descends to $Z$ up to real linear equivalence.
A divisorial contraction gives a $\Q$-factorial dlt pair.

If $g$ is small and $F$ is a rational klt adjoint negative on
$R$, a flip for $F$ is a flip for $D$ and conversely. The
flipped pair is $\Q$-factorial dlt and $\rho(X^+/Z)=1$.
\end{lemma}
\begin{proof}
Choose such an $F$ by decreasing $B$ slightly and approximating
rationally. By Proposition~\ref{g:ground} the ray is rational
and isolated among the extremal rays. Lemma~\ref{c:isolate}
gives a rational nef support $N$ with $N-F$ ample over $T$.
Thus Proposition~\ref{g:ground} and Stein factorization give
$g$ with $\NE(X/Z)=R$ by Lemma~\ref{pre:face}.

Let $M$ be $\Q$-Cartier and trivial on $R$. Then $M-F$ is ample
over $Z$. Hence $M$ is semiample over $Z$ and its morphism
factors through $g$. Thus $M\sim_\Q g^*M_Z$ with $M_Z$
$\Q$-Cartier. Triviality on
$R$ is a rational linear condition, giving the real assertion.
If $g$ is divisorial, each exceptional prime is negative on $R$
by negativity, so it contains every contracted curve and is unique.
Thus $Z$ is $\Q$-factorial as in Lemma~\ref{c:birational}.

In the small case $D\sim_{\R,Z}aF$ for some $a>0$ by descent.
This persists on every small model over $Z$, proving equivalence
of the flips since a rational Weil divisor which is real Cartier
is $\Q$-Cartier. Likewise every prime $P$ satisfies
$P\sim_{\Q,Z}cF$ for some $c\in\Q$. Thus
$P^+\sim_{\Q,Z}cF^+$, giving $\Q$-factoriality and
$\rho(X^+/Z)\le1$. Equality holds since otherwise $X^+=Z$ would
be $\Q$-factorial, impossible for a nontrivial small contraction.
In both cases Lemma~\ref{pre:comparison} gives strict discrepancy
improvement over the exceptional loci, so dlt persists.
\end{proof}

\begin{proposition}\label{g:geometric}
Over an algebraically closed field there is a step on every
$D$-negative extremal ray.
Every $D$-MMP terminates if $D$ is pseudo-effective over $T$.
If $Q\ge0$, $(X,B+Q)$ is dlt and $D+Q$ nef over $T$, a program
with scaling of $Q$ exists and every such program terminates.
\end{proposition}
\begin{proof}
Apply Lemma~\ref{g:steps} and Proposition~\ref{c:flip} for
existence. Suppose $D$ is pseudo-effective. If $\dim T=0$ use
Theorem~\ref{f:termination}. Otherwise $D$ restricts to a
pseudo-effective divisor on the generic fiber. Indeed restriction
preserves effectivity and respects numerical equivalence by
spreading out a curve in a flat family and specializing its
degree to a closed fiber, counting generic lengths. Since $f$
is a contraction and the generic fiber has dimension at most
two, \cite[Lemma~2.15]{HNT}, valid for all $p>0$, gives
$D\sim_{\R,T}M\ge0$. Apply Proposition~\ref{c:termination}.

For scaling use Lemma~\ref{f:parameters} with
Proposition~\ref{g:cone}. An infinite program would make $D$
pseudo-effective, contradicting the preceding case.
\end{proof}

\subsection{Lifting a prescribed step}
A contraction of one ray over $k$ may contract several independent
classes over $\bar k$. Starting on a small $\Q$-factorialization
of $\bar X$, we construct the flip and lift the step by running
a single program over the geometric target.

\begin{lemma}\label{g:lift}
Let $g\colon X\to Z$ in Lemma~\ref{g:steps} be birational and
take any small $q\colon Y\to\bar X$ as in Lemma~\ref{g:small}.
There is a finite nonempty sequence of $q^*\bar D$-steps
over $\bar Z$, extremal over $\bar T$, whose last model has a
small morphism $h\colon Y'\to\bar Z$ and adjoint $D'$ nef
over $\bar Z$. If $g$ is small, then for every
rational klt adjoint $F$ negative over $Z$ the transform $F'$ of
$q^*\bar F$ is semiample over $\bar Z$.
\end{lemma}
\begin{proof}
Run the program over $\bar Z$ by Proposition~\ref{g:geometric}.
Every Cartier divisor is big over this birational base, by twisting
from the base after subtracting an ample divisor. A curve dominating
a component of the geometric pullback of a contracted curve has
negative degree by \eqref{g:degree}. Thus the program is finite
and nonempty. On every model $V$ the cone $\NE(V/\bar Z)$ is a
face of $\NE(V/\bar T)$ by Lemma~\ref{pre:face}.

If $g$ contracts a prime $E$, write $D=g^*D_Z+bE$ with
$D_Z=g_*D$. Both $D$ and $E$ are negative on the ray, so $b>0$.
Pulling back and pushing forward gives $D'=h^*\bar D_Z+bE'$,
where $E'$ is the sum of the surviving components of $\bar E$.
Thus $E'$ is nef and exceptional over $\bar Z$, hence zero.
These were the only possible exceptional primes since $q$ is
small and no step extracts a divisor.

If $g$ is small all models are small over $\bar Z$ for the same
reason. The relation $D\sim_{\R,Z}aF$ with $a>0$ persists on
each model by pushforward. Thus each step is also a step for
the klt adjoint $q^*\bar F$. Its nef transform $F'$ is semiample
by Proposition~\ref{c:bigbpf}.
\end{proof}

\begin{proposition}\label{g:flip}
In Lemma~\ref{g:lift} the flip exists over $k$ if $g$ is small.
In either case, writing $X^+$ for the resulting model, we have
a small crepant morphism $q^+\colon Y'\to\bar X^+$.
\end{proposition}
\begin{proof}
In the divisorial case take $q^+=h$. Otherwise take $r>0$ with
$rF$ Cartier and $rF'$ Cartier and relatively generated. Put
\[
            \mathcal R=\bigoplus_{m\ge0}g_*\OO_X(mrF).
\]
By flat base change $\overline{\mathcal R}$ is the section
algebra of $rF'$ over $\bar Z$, since sections on the two small
models satisfy the same inequalities in codimension one.
The Stein factorization of the morphism given by $rF'$ writes
it as the pullback of a relatively ample divisor on a normal
model $W$. Thus $\overline{\mathcal R}$ is finitely generated
with relative Proj $W$. Both maps $Y'\to W\to\bar Z$ are small
since their composite is small.

Finite generation descends. On affine opens write homogeneous
generators as finite sums of tensors. Their coefficients in
$\mathcal R$ generate by faithful flatness. Thus
$X^+=\Proj_Z\mathcal R$ is projective, normal and small over $Z$,
as its base change is $W$. For sufficiently divisible $m$ the
relatively ample $\OO_{X^+}(m)$ agrees with $\OO_{X^+}(mrF^+)$
in codimension one, hence everywhere by reflexivity.
This gives the $F$-flip, unique by the same section algebra
description, and thus the $D$-flip by Lemma~\ref{g:steps}.
The small map $Y'\to W$ is crepant.
\end{proof}

\subsection{Scaling}
Write $D_i=K_{X_i}+B_i$ and $g_i\colon X_i\to Z_i$ on successive
models over $k$. Choose a small $q_1\colon Y_1\to\bar X_1$ by
Lemma~\ref{g:small}. We can now lift any sequence of birational
steps, using at each subsequent stage the small model
$q_i\colon Y_i\to\bar X_i$ obtained at the preceding step.

\begin{lemma}\label{g:scale}
Let $H$ be ample over $T$ with $D+H$ nef over $T$. A program
with scaling of $H$ can be continued whenever the adjoint is
not nef. Its birational steps lift with scaling of $q_1^*\bar H$.
Each geometric step lifting a given step has its scaling number.
\end{lemma}
\begin{proof}
On $Y_1$ the divisor $q_1^*\bar H$ is semiample over $\bar T$.
By Lemma~\ref{pre:perturb} take $Q\sim_{\R,\bar T}q_1^*\bar H$
effective with $(Y_1,B_{Y_1}+Q)$ dlt. We make this choice only
over $\bar k$, cf.\ \cite[Lemma~6.1 and Remark~6.3]{HNT}.
The transforms satisfy $Q_i\sim_{\R,\bar T}q_i^*\bar H_i$ by
smallness of $q_i$ and pushforward at the surviving primes.
Thus $D_i+tH_i$ is nef over $T$ exactly when
$q_i^*\bar D_i+tQ_i$ is nef over $\bar T$.

Suppose the lift so far has scaling of $Q$ and $D_i$ is not nef.
By Lemma~\ref{f:parameters} as in Proposition~\ref{g:geometric}
the geometric program can be continued. Its next scaling number
$\lambda_i>0$ is also the nef
threshold over $k$. By the map in Proposition~\ref{g:ground}
a geometric scaling ray gives a $D_i$-negative class in
$\NE(X_i/T)\cap(D_i+\lambda_iH_i)^\perp$. An extreme point
minimizing $D_i$ on a compact ample slice of this face gives
the required extremal ray.

Choose any $D_i$-negative extremal ray of this face. For a birational step Lemma~\ref{g:steps}
gives $D_i+\lambda_iH_i\sim_\R g_i^*P_i$ with $P_i$ nef over $T$
by lifting curves. On every intermediate model $h_V\colon V\to\bar Z_i$
of Lemma~\ref{g:lift} we therefore have
\[
          D_V+\lambda_iQ_V\sim_{\R,\bar T}h_V^*\bar P_i .
\]
Indeed the same rational functions and pullbacks from $\bar T$
give the equivalence throughout. Hence the adjoint at $\lambda_i$
remains nef over $\bar T$ and trivial over $\bar Z_i$, and its
pullbacks agree by Lemma~\ref{pre:comparison}. On each chosen
ray $R$ we have
\[
     (D_V+tQ_V)\cdot R=(1-t/\lambda_i)D_V\cdot R<0
               \qquad(0\le t<\lambda_i).
\]
Thus every step has scaling number $\lambda_i$, as claimed.
\end{proof}

\begin{proof}[Conclusion of the proof of Theorem~\ref{main:mmp}]
Proposition~\ref{g:ground}, Lemma~\ref{g:steps} and
Proposition~\ref{g:flip} give (i) and (ii). An infinite program
would lift to an infinite geometric program since each sequence
in Lemma~\ref{g:lift} is nonempty. If $D$ is pseudo-effective,
so is $q_1^*\bar D$ by continuity and preservation of effectivity.
For a program with scaling the lift has scaling of $Q$ by
Lemma~\ref{g:scale}. Both cases contradict Proposition~\ref{g:geometric}.
This proves (iv) and existence and termination in (iii).

As in Corollary~\ref{f:scaling}, pseudo-effectivity persists
under birational steps and excludes a fiber type contraction.
Conversely a nef endpoint implies pseudo-effectivity by comparison
on a common resolution and pushforward to $X$. Such an endpoint
is a log minimal model by strict discrepancy improvement for the
contracted primes. Otherwise we obtain a Mori fiber space.
\end{proof}

\section*{Use of artificial intelligence}
ChatGPT for academic researchers Astra $\geq 6$ was extensively used in developing and checking the
arguments, drafting and revising the manuscript, and verifying
references. Their contributions include the cocycle construction,
the analysis of the restricted algebra,  the proof using $D$-trivial flips and a surface
section, and the arguments for termination and descent.

 We, the humans, planned the line of attack, many of the proof simplifications and many references that simplified, modified and shortened many arguments. In the near future, with a better understanding, the humans think that they will be able to improve the exposition, further simplify and streamline the main ideas, and most importantly add precise human contributions to this project. 

\bibliographystyle{amsalpha}
\bibliography{Threefold_MMP}
\end{document}